\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1.16in,vmargin=1.08in]{geometry}
\usepackage{amsmath,amscd,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Desuspensions and Invariant Sections of the Suspension Homomorphism},
 pdfauthor={Xujiang Tang},
 pdfsubject={Unstable homotopy theory and representations of categories},
 pdfkeywords={suspension homomorphism, desuspension, zeroth homology, permutation modules, symmetric powers}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{criterion}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}

\DeclareMathOperator{\Sym}{Sym}
\newcommand{\cat}{\mathcal C}
\newcommand{\kv}{\mathbb F_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}

\newcommand{\TS}{\operatorname{TS}^2}
\newcommand{\CP}{\mathbb{CP}}

\newcommand{\tens}{\mathcal T}
\newcommand{\alts}{\mathcal R}
\newcommand{\inv}{\mathcal S}
\newcommand{\vl}{\Phi}
\newcommand{\id}{\mathrm{id}}
\newcommand{\del}{\partial}
\newcommand{\la}{\lambda}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\rk}{rank}
\newcommand{\br}{\mathfrak b}
\newcommand{\sset}{\operatorname{Sec}_{\Sigma}}
\newcommand{\altmap}{\operatorname{alt}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\numberwithin{equation}{section}
\title[Desuspensions and invariant sections]{Desuspensions and Invariant Sections\\
of the Suspension Homomorphism}
\author{Xujiang Tang}
\date{}
\begin{document}
\begin{abstract}
Let $Z=\Sigma Y$, where $Y$ is a connected based CW complex of
finite type. We construct the unique section of
$\pi_5(\Sigma Z)\to\pi_6(\Sigma^2Z)$ natural in $Y$.
For finite wedges $Z$ of copies of $\Sigma L(2^r,1)$ with $r\ge1$
fixed, we classify families of sections compatible with all maps
realizing a diagram $V$ on $H_2(Z;\F)$. They correspond to natural
commutative bilinear products on $V^*$ with $x^2=x$. A family
comes from desuspensions precisely when its product is associative.
Existence of a compatible family characterizes the additive image
of zeroth homology over $\F$. Over $\kv$ we detect this image in
degree $p$ of the augmentation filtration.
\end{abstract}
\maketitle

\section{Introduction}
For a simply connected space $Z$, the Freudenthal suspension
theorem gives an isomorphism
$\pi_i(\Sigma Z)\to\pi_{i+1}(\Sigma^2Z)$ for $i\le4$.
In the next degree the suspension homomorphism
\begin{equation}\label{question}
             E_Z:\pi_5(\Sigma Z)\longrightarrow\pi_6(\Sigma^2Z)
\end{equation}
is onto, but a class may have more than one lift.
When $Z$ is itself a suspension, each choice of desuspension
gives an additive section of $E_Z$. Can one choose a section
preserved by every self-homotopy equivalence of $Z$? Must such
a section come from a desuspension?

Consider $Z=\Sigma(\mathbb{RP}^3\vee\mathbb{RP}^3)$. Of its
sixteen sections, just one is invariant. Three come from
desuspensions, but the invariant section is not among them
(Example~\ref{three}). The distinction comes down to
whether a product on a two-dimensional vector space is associative.

The same distinction occurs in a realization problem for zeroth
homology. A diagram of spaces gives, on taking $H_0$ over a
field, a diagram of vector spaces with bases indexed by path
components. Each arrow sends basis vectors to basis vectors.
Bauer, Botnan, Oppermann and Steen \cite[Questions~1.2 and~1.3]{BBOS}
ask which diagrams occur as \emph{direct summands} of such
diagrams. What remains of the bases on passing to a summand?

Over $\F$ the dual of a vector space with a specified basis is
an algebra of functions under pointwise multiplication. Suppose
$i$ includes a summand of the dual diagram and $q$ is a retraction.
The summand inherits a product satisfying
\[
           x*y:=q\big(i(x)i(y)\big),\qquad
           x*x=q\big(i(x)^2\big)=q i(x)=x .
\]
This product is commutative, but it need not be associative.
We prove that the existence of such a natural product characterizes
the summands. For wedges of suspended lens spaces of the same
$2$-power order, the product records a family of compatible sections
of \eqref{question}. Associativity singles out precisely those
families that come from desuspensions.

\subsection*{The natural section}
Throughout the homotopy-theoretic part of the paper, spaces are
connected based CW complexes of finite type and maps and homotopies
preserve basepoints. Suspensions are reduced and homology is
integral unless otherwise indicated. For simply connected $Z$ put
\[
 A=H_2Z,\quad D=H_4Z,\quad
 P(Z)=\pi_5(\Sigma Z),\qquad Q(Z)=\pi_6(\Sigma^2Z).
\]
A section is a homomorphism $s:Q(Z)\to P(Z)$ with $E_Zs=\id$.
Let $h_Z:Q(Z)\to D$ be the Hurewicz homomorphism followed by
homology desuspension. Since $\Sigma Z$ is $2$-connected, the
Hurewicz and suspension isomorphisms give
$\pi_3(\Sigma Z)\cong H_3(\Sigma Z)\cong A$.

\begin{theorem}\label{A}
For every $Y$ there is a natural short exact sequence
\begin{equation}\label{basic}
 0\longrightarrow \bigwedge\nolimits^2 H_1Y
 \xrightarrow{\ \br\ } P(\Sigma Y)
 \xrightarrow{\ E_{\Sigma Y}\ } Q(\Sigma Y)\longrightarrow0,
 \qquad \br(x\wedge y)=[x,y].
\end{equation}
There is a unique family of sections $s_Y$ of $E_{\Sigma Y}$
which is natural with respect to all maps $Y\to Y'$.
\end{theorem}

For a fixed $Y$ the other sections are obtained by adding
$\br u$ to $s_Y$, where $u:Q(\Sigma Y)\to\bigwedge^2 H_1Y$
is any homomorphism. Uniqueness concerns the family satisfying
\[
                 P(\Sigma g)s_Y=s_{Y'}Q(\Sigma g)
\]
for every $g:Y\to Y'$. This identity need not hold with an
arbitrary map $\Sigma Y\to\Sigma Y'$ in place of $\Sigma g$.

By a \emph{presentation} of $Z$ as a suspension we mean a pair
$(Y,e)$ where $e:\Sigma Y\to Z$ is a homotopy equivalence. Let
\begin{equation}\label{setdefinition}
 s_{Y,e}=P(e)s_YQ(e)^{-1},\qquad
 \sset(Z)=\{s_{Y,e}:(Y,e)\text{ presents }Z\}.
\end{equation}
Changing $e$ to $fe$ for a self-homotopy equivalence $f$ of $Z$
changes $s_{Y,e}$ to $P(f)s_{Y,e}Q(f)^{-1}$. We call a section $s$
\emph{invariant} if $P(f)s=sQ(f)$ for every such $f$, whether
or not $s$ belongs to $\sset(Z)$.

On each class in $Q(Z)$, two induced sections differ by a sum of
Whitehead products. To compute the coefficients we use, on each
desuspension $Y$, the pairings
\begin{equation}\label{introform}
  (x,y)\longmapsto\langle\bar x\smile\overline{\beta_{2^r}y},
                           \bar z\rangle,\qquad
 x,y\in H^1(Y;\Z/2^r),\quad z\in H_3Y ,
\end{equation}
where $\beta_{2^r}$ is the integral Bockstein and bars denote
reduction modulo two. When $r=1$ the product is $xy^2$.
The exact formula is given in \eqref{difference}.

\subsection*{Compatible choices}
Let $\cat$ be a small category and let $V$ be a covariant
functor from $\cat$ to finite-dimensional $\F$-vector spaces.
Fix $r\ge1$. For each object $i$ put
\[
       Z_i=\bigvee^{\dim V_i}\Sigma L(2^r,1),
       \qquad H_2(Z_i;\F)\cong V_i ,
\]
where $L(m,1)$ is the three-dimensional lens space, the empty
wedge is a point, and the identifications are fixed. For each
arrow $a:i\to j$ consider \emph{all} based maps $f:Z_i\to Z_j$
inducing $V(a)$ on mod-two homology in degree two. Such maps
exist by Lemma~\ref{realizemap}. Call a family of sections
$(s_i)$ \emph{compatible} if
\begin{equation}\label{compatibility}
\begin{CD}
 Q(Z_i) @>{s_i}>> P(Z_i)\\
 @V{Q(f)}VV @VV{P(f)}V\\
 Q(Z_j) @>{s_j}>> P(Z_j)
\end{CD}
\end{equation}
commutes for every such $f$. This includes all lifts of the
identity arrows. We do not assume that a functorial choice of
the maps $f$ has been made.

For a field $k$ and a diagram of sets $S$, write $k[S]$ for its
objectwise linearization. Call $V$ \emph{additively realizable}
if it is a direct summand of some $k[S]$ as a diagram. Equivalently $V$
belongs to the additive image of $H_0(-;k)$ on diagrams of arbitrary
spaces: take path components
in one direction and discrete spaces in the other. A \emph{coherent
basis} consists of a basis at each object such that every arrow
sends basis vectors to basis vectors or zero. This amounts to
realization by reduced $H_0$ of pointed spaces \cite[Section~3]{BBOS}.
We write $V^*$ for the contravariant diagram obtained by dualizing
each vector space and each arrow.

\begin{theorem}\label{diagrams}
Let $V$ be a diagram of finite-dimensional $\F$-vector spaces
and form the wedges $Z_i$ above for a fixed $r\ge1$.
Compatible families of sections correspond bijectively to natural
commutative bilinear products on $V^*$ satisfying $x*x=x$.
Under this correspondence a family is induced by desuspensions
if and only if the product is associative. In particular:
\begin{enumerate}
\item[(a)] A compatible family of sections exists if and only if
$V$ is additively realizable over $\F$.
\item[(b)] A compatible family in which each section is induced
by a desuspension exists if and only if $V$ has a coherent basis.
Such families are in bijection with the coherent unordered bases.
\end{enumerate}
\end{theorem}

In (b) one can choose the desuspensions to form a strict diagram of
spaces inducing $V$ on $H_1(-;\F)$. This does not mean that every
map in \eqref{compatibility} desuspends. Thus the difference between a summand of a
linearization and a pointed linearization is detected by suspension
in a single degree.

\subsection*{A criterion over prime fields}
For a finite-dimensional $\F$-space $V$, put
$\TS V=(V\otimes_{\F} V)^{\mathfrak S_2}$. An element $B$ of $\TS V$ is
a symmetric bilinear form on $V^*$. Its diagonal $\del B\in V$
is defined by $x(\del B)=B(x,x)$.
Multiplication enters through the duality
\[
\begin{CD}
 \TS V @>{\del}>> V\\
 @V{\cong}VV @VV{\cong}V\\
 (\Sym^2(V^*))^* @>{\mathrm{Fr}^*}>> V^{**}
\end{CD}
\qquad \mathrm{Fr}(x)=x^2 .
\]
Indeed, if $F$ splits $\del$, the dual multiplication satisfies
\[
        (x*y)(v)=F(v)(x,y),\qquad
        (x*x)(v)=x(\del F(v))=x(v).
\]
Lemma~\ref{link} identifies the splittings $F$ with compatible
families; Proposition~\ref{bool} detects associativity.

Over $\kv$ the $p$th power plays the role of the square.
For a finite-dimensional $\kv$-space $V$ let $I(V)$ be the
augmentation ideal in the group algebra $\kv[V]$ of its additive
group. We identify $I(V)/I(V)^2$ naturally with $V$ and apply
these constructions objectwise.

\begin{theorem}\label{frobenius}
Let $V$ be a diagram of finite-dimensional $\kv$-vector spaces
over a small category. The following are equivalent:
\begin{enumerate}
\item[(i)] $V$ is additively realizable.
\item[(ii)] $I(V)/I(V)^{p+1}\to V$ has a natural linear section.
\item[(iii)] The map $\mathrm{Fr}:V^*\to\Sym^p(V^*)$, $x\mapsto x^p$,
has a natural linear retraction.
\item[(iv)] There is an isomorphism of diagrams of augmented algebras
\[
      \Sym(V)/(v^p:v\in V)\ \cong\ \kv[V]
\]
inducing the identity on indecomposables.
\end{enumerate}
For $m\ge p$ every natural linear section of $I(V)/I(V)^{m+1}\to V$
lifts to a natural linear section of $I(V)\to V$.
\end{theorem}

The pointed splitting test in \cite[Corollary~4.4]{BBOS}
uses the entire augmentation ideal. For an object of dimension $d$, the
auxiliary space thus has dimension $p^d-1$, compared with
$\binom{d+p-1}{p}$ in (iii). Degree $p$ is sharp:
$I(V)/I(V)^p\to V$ always splits naturally, whereas (ii) can
fail (Proposition~\ref{closure}). To prove sufficiency we show
that a symmetric $p$-linear operation
with $b(x,\ldots,x)=x$ extends to polynomial functions of
all degrees without an associativity hypothesis. We construct
the extension by summing over rooted trees.

For diagrams given by finitely many objects and generating
arrows, the resulting linear system has polynomial size over
each fixed finite field (Corollary~\ref{poly}). For an outward
star of quotient maps by lines over $\F$, we obtain a
classification: the diagram is additively realizable exactly
when the binary matroid of the kernel vectors is graphic
(Theorem~\ref{star}). In particular this gives a direct proof
of the nonrealizability checked by computer algebra in
\cite[Example~4.6]{BBOS}.

\subsection*{Symmetries}
For a finite group $H$ acting on an $\F$-space, a coherent basis
is a basis permuted by $H$. For a summand of a permutation module
it suffices that a Sylow $2$-subgroup permute a basis. Applying
Theorem~\ref{diagrams} to $H$ as a one-object category gives the
following result.

\begin{theorem}\label{group}
Let $Z=\bigvee^n\Sigma L(2^r,1)$ with $n,r\ge1$. Let
$H\le\GL(H_2(Z;\F))$ and let $\mathcal E_H$ consist of the
based self-homotopy equivalences of $Z$ inducing elements of
$H$. There is an $\mathcal E_H$-invariant section of $E_Z$ if
and only if a Sylow $2$-subgroup of $H$ permutes some basis of
$H_2(Z;\F)$. There is such a section induced by a desuspension
if and only if $H$ itself permutes some basis.
\end{theorem}

The conditions coincide for $2$-groups. In contrast, for every
$n\ge2$ there is a cyclic $H$ for which the unique
$\mathcal E_H$-invariant section does not come from a desuspension
(Corollary~\ref{fieldaction}).
For summands of different orders we find suspensions $X,X'$ with
$\Sigma X\simeq\Sigma X'$ for which only one of $E_X,E_{X'}$
admits an invariant section (Section~\ref{sec:mixed}).

\subsection*{Relation to previous work}
For finite posets Brodzki, Burfitt and Pirashvili
\cite[Theorem~5.9]{BBP} show that a diagram with a coherent basis
is a summand of a linearization. Bauer et al.\ \cite{BBOS}
study the additive image for general indexing categories,
including grids and quivers. They also ask which closure properties
survive a restriction on morphisms. For morphisms preserving the
retractions in Theorem~\ref{frobenius}, images and cokernels remain
additively realizable, but kernels need not (Proposition~\ref{closure}).

So and Theriault \cite{ST}, Li \cite{Li}, Li and Zhu \cite{LZ},
and Amelotte, Cutler and So \cite{ACS} study suspension
splittings of manifolds and Poincar\'e duality complexes.
Li, Pan and Wu \cite{LPW} use such splittings to study integral
cohomotopy sets under hypotheses excluding $2$-torsion.
Here the suspension is fixed and the choice of desuspension
varies. In particular it is the $2$-primary part of $H_2Z$
which accounts for the variation in \eqref{difference}. A related
problem is to describe the comultiplications on a space
\cite{BH,AG,GG}. Proposition~\ref{coH} shows that
the section depends only on the comultiplication transported
from a suspension.

Sections~\ref{sec:free} and~\ref{sec:star} are purely algebraic.
The proof of Theorem~\ref{A} occupies Sections~\ref{sec:james}
and~\ref{sec:natural}. In Sections~\ref{sec:symmetries} and
\ref{sec:blocks} we use it to prove Theorem~\ref{diagrams}.
Sections~\ref{sec:groups} and~\ref{sec:mixed} treat symmetries
and cyclic summands of different orders.

\newpage
\subsection*{Methodology}
The author posed the question of which invariant sections arise
from desuspensions and directed the investigation. The construction
of the natural section in Theorem~\ref{A} goes back to the author's
earlier manuscript on integral relations and equivariant lifting.
Its key ingredient is the pairing \eqref{pair} of a degree-one
class with an integral Bockstein.

The author used OpenAI Codex (GPT-5, December 2026 to January 2027)
for literature searches, proof development and checking, and
drafting and revising the manuscript. Codex assisted with
Theorem~\ref{A}, suggested the connection with Bauer et al.\
\cite{BBOS} and proposed statements and proof drafts for
Theorems~\ref{diagrams}--\ref{group} and the results on morphisms,
graphic matroids and mixed cyclic orders.

No experimental data or formal proof verification were used.
The author has personally worked through every proof.
The author takes full responsibility for the content of the paper.

\section{The additive image of zeroth homology}\label{sec:free}

Throughout this section $k=\kv$ unless otherwise stated.
The category $\cat$ need not be finite. Each $V_i$ is finite
dimensional, with no uniform bound assumed. We suppress the
index when working at one object.

\subsection{The augmentation filtration}
In $k[V]$ put $t_v=[v]-[0]$. The elements $t_v$ for $v\ne0$
form a basis of $I=I(V)$, and
\[
 t_{v+w}=t_v+t_w+t_vt_w,\qquad t_v^p=t_{pv}=0.
\]
Thus for a basis $e_1,\ldots,e_d$ of $V$ we have
\[
 k[T_1,\ldots,T_d]/(T_1^p,\ldots,T_d^p)
       \xrightarrow{\ \cong\ } k[V],\qquad T_i\longmapsto t_{e_i}.
\]
The first identity above gives surjectivity, and both sides have
dimension $p^d$.
In particular $v\mapsto t_v\bmod I^2$ is a natural linear
isomorphism $V\cong I/I^2$.

The pointed free space on $V$ has basis $V\setminus\{0\}$.
Under the identification $v\mapsto t_v$ its counit is
\begin{equation}\label{evaluation}
              \pi:I(V)\longrightarrow V,\qquad t_v\longmapsto v .
\end{equation}
By \cite[Corollary~4.4]{BBOS}, condition (i) of
Theorem~\ref{frobenius} is equivalent to a natural splitting of $\pi$.
Indeed, if $\pi$ splits, then $V$ is a summand of
$k[V]=k[0]\oplus I(V)$. Conversely, given a retraction
$q:k[S]\to V$ with section $j$, set
\[
 \widetilde q:k[S]\longrightarrow I(V),\quad
 [s]\longmapsto t_{q([s])},\qquad \pi\widetilde qj=qj=\id .
\]
The formula is natural even when an arrow kills $q([s])$, since
$t_0=0$.

To see how much of $I$ is needed, dualize its filtration
(cf.\ \cite{Passi}). For $W=V^*$ we have
\begin{equation}\label{functions}
 k^{W^*}=\Sym(W)/(x^p-x:x\in W),\qquad
 \mathcal A(W)=\{f:W^*\to k\mid f(0)=0\}\cong I^* .
\end{equation}
The isomorphism on the right pairs $f$ with $t_v$ by evaluation.
For $g:W\to W'$ the induced map is $\mathcal A(g)f=f\circ g^*$.
For the first identity, monomials with each exponent less than
$p$ span the quotient and are independent as functions by the
one-variable root bound and induction. There are $p^d$ of them.

Let $\mathcal A_{\le m}(W)$ consist of the functions represented
by polynomials of degree at most $m$ with zero constant term.
Writing $\Delta_v f(u)=f(u+v)-f(u)$, we have
\[
 \langle f,t_{v_1}\cdots t_{v_j}\rangle
     =(\Delta_{v_1}\cdots\Delta_{v_j}f)(0).
\]
Each difference lowers degree, so $\mathcal A_{\le m}(W)$
annihilates $I^{m+1}$. Both it and $I/I^{m+1}$ have bases
indexed by $0<\sum a_i\le m$, $0\le a_i<p$. In particular
\begin{equation}\label{passi}
 (I/I^{m+1})^*=\mathcal A_{\le m}(W)\cong
 \begin{cases}
  \displaystyle\bigoplus_{j=1}^m\Sym^j W,&1\le m<p,\\[4pt]
  \displaystyle\Sym^p W\oplus\bigoplus_{j=2}^{p-1}\Sym^j W,&m=p .
 \end{cases}
\end{equation}
In degree $p$ only the pure powers of the basis elements
require reduction, and they give exactly the linear monomials.
The decompositions are natural since evaluation is natural.
The inclusion of $W$ is the first summand below degree $p$,
but at degree $p$ it is $x\mapsto (x^p,0)$.
Thus (ii) and (iii) are equivalent, whereas at any lower degree
projection onto $W$ is already a natural retraction.

\subsection{Extending a retraction}
In characteristic two, how should we evaluate $xyz$ when the
product $*$ dual to a splitting of $\del$ is not associative? Set
\[
 B_3(x,y,z)=(x*y)*z+(x*z)*y+(y*z)*x .
\]
This is symmetric and $B_3(x,x,z)=(x*x)*z+2(x*z)*x=x*z$.
The same cancellation works in all degrees.

\begin{lemma}\label{trees}
Let $b:\Sym^p W\to W$ be linear with $b(x^p)=x$. There is a linear
retraction $R_b:\mathcal A(W)\to W$ extending $b$ on products of
$p$ linear functions. If $f:W\to W'$ satisfies $fb=b'\Sym^p(f)$,
then $fR_b=R_{b'}\mathcal A(f)$.
\end{lemma}

\begin{proof}
Take rooted trees with $d$ leaves labelled $1,\ldots,d$ and
$p$ unordered children at each internal vertex. Put $x_i$ at
leaf $i$ and evaluate upwards using $b$. Sum the root values over
isomorphism classes to obtain $B_d(x_1,\ldots,x_d)$. The sum is
finite since a tree with $N$ internal vertices has $d=1+(p-1)N$;
an empty sum is zero. Relabelling shows that $B_d$ is symmetric,
so it defines a map $\Sym^d W\to W$. We have $B_1=\id$, $B_p=b$
and, for $d\ge p$,
\begin{equation}\label{treecollapse}
 B_d(\underbrace{x,\ldots,x}_{p},x_{p+1},\ldots,x_d)
       =B_{d-p+1}(x,x_{p+1},\ldots,x_d).
\end{equation}
Cycle the first $p$ labels. Trees in the same orbit have
equal values, so orbits of size $p$ contribute zero.
In a fixed tree, consider the lowest common ancestor of the
marked leaves. Its children meeting them are permuted transitively.
The partition of the $p$ marks has more than one part and all
parts have equal size. Primality forces $p$ singletons. None of these
children can have an unmarked leaf below it, as that label is
fixed. The marked leaves are therefore siblings. Conversely,
siblings can be cycled without changing the tree.

Collapsing the siblings to one leaf identifies the fixed trees
with those on the right of \eqref{treecollapse}: expand that leaf
to invert the operation. The value is unchanged since $b(x^p)=x$.
Let $B:\Sym^{+}W\to W$ have components $B_d$. For $M=y_1\cdots y_s$,
\[
 B((x^p-x)M)
 = B_{p+s}(x,\ldots,x,y_1,\ldots,y_s)
   -B_{1+s}(x,y_1,\ldots,y_s)=0 .
\]
This includes $M=1$, so \eqref{functions} gives the extension.
The identity $fb=b'\Sym^p(f)$ moves $f$ from the root to the
leaves of each tree, giving $fR_b=R_{b'}\mathcal A(f)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{frobenius}]
By reduction (i) implies (ii), and \eqref{passi} gives
(ii)$\Leftrightarrow$(iii). In (iii) the dual arrows preserve
$b$, so Lemma~\ref{trees} splits $V^*\to\mathcal A(V^*)$ naturally.
The dual section $s$ of $\pi$ proves (i).

Since every element of $I$ has $p$th power zero, $s$ extends to
\[
 \varphi:T=\Sym(V)/(v^p:v\in V)\longrightarrow k[V] .
\]
This map induces the identity on indecomposables. Hence it is
onto on associated graded algebras, as $\operatorname{gr}_I k[V]$
is generated in degree one. At each object of dimension $d$, both
filtrations vanish above degree $d(p-1)$ and both algebras have
dimension $p^d$. Thus $\varphi$ is an isomorphism. Conversely,
restriction to the generators in (iv) splits $\pi$.

For $m\ge p$ a given section $s_m$ yields (ii) by reduction,
hence $\varphi$. Since $T$ is generated in degree one,
$\varphi^{-1}(I^{m+1})=\bigoplus_{j>m}T_j$. Thus $s_m$ lifts to
\[
 V\xrightarrow{\ s_m\ }I/I^{m+1}\xrightarrow{\ \bar\varphi^{-1}\ }
 \bigoplus_{j=1}^m T_j\ \lhook\joinrel\longrightarrow\
 \bigoplus_{j\ge1}T_j\xrightarrow{\ \varphi\ }I .\qedhere
\]
\end{proof}

\subsection{The size of the test}
Suppose $\cat$ has finitely many objects and a finite set of
generating arrows. Put $d_i=\dim_k V_i$ and $L_a=V(a)^*$ for
each generator $a:i\to j$. It suffices to solve
\[
 R_i(x^p)=x,\qquad R_i\Sym^p(L_a)=L_a R_j
\]
for linear maps $R_i:\Sym^p(V_i^*)\to V_i^*$, with the first
equation imposed on basis vectors. Linearity of Frobenius over $k$ gives
the first equation for all $x$; the second is preserved under
composition. The numbers of unknowns and scalar equations are
\begin{equation}\label{size}
 \sum_i d_i\binom{d_i+p-1}{p},\qquad
 \sum_i d_i^2+\sum_{a:i\to j}d_i\binom{d_j+p-1}{p}.
\end{equation}
Over $\F$ one can prescribe the squares from the outset,
leaving only $\sum_i d_i\binom{d_i}{2}$ unknowns. In contrast,
the system from \eqref{evaluation} has
$\sum_i d_i(p^{d_i}-1)$ unknowns. Compare
\cite[Proposition~4.7, Remark~4.9 and Section~5.3]{BBOS}.
The projective variant in \cite[Section~5.3]{BBOS} replaces
$p^{d_i}-1$ by $(p^{d_i}-1)/(p-1)$. For fixed $p$ this is
still exponential in $d_i$. This comparison is between two
linear systems, not a lower bound for the membership problem.

\begin{corollary}\label{poly}
Over a fixed finite field the number of field operations needed
to decide additive realizability is bounded by a polynomial in
$\sum_i d_i$ and the numbers of objects and generating arrows.
\end{corollary}
\begin{proof}
For fixed $p$, the symmetric power matrices are obtained by
expanding products of $p$ linear forms, and Gaussian elimination
in \eqref{size} gives the result over $\kv$.

For a finite extension $K/\kv$ of degree $e$ the $p$th power
map need not be $K$-linear. Work instead over the prime field,
as in the scalar restriction argument in \cite[Section~10]{BBOS}.
Restriction of scalars takes a $K$-linearized set to $e$ copies of its
$\kv$-linearization. Conversely, $V$ is a natural $K$-linear
summand of $K\otimes_{\kv}\operatorname{Res} V$. Indeed,
$K\otimes_{\kv}K$ is a product of copies of $K$, indexed by
the field automorphisms, by separability and the Chinese
remainder theorem. The factor corresponding to multiplication
is a $K$-bimodule summand. Tensoring over the second copy of
$K$ with $V$ gives the assertion. Since extending scalars takes
$\kv[S]$ to $K[S]$ and preserves retractions, $V$ is additively
realizable if and only if $\operatorname{Res} V$ is. Apply
\eqref{size} with dimensions $ed_i$.
\end{proof}

\subsection{Morphisms preserving a splitting}
Following the suggestion after \cite[Question~11.2]{BBOS}, we
restrict the morphisms. Choose retractions $b_V,b_W$ on $V^*,W^*$
as in Theorem~\ref{frobenius}(iii). A morphism $f:V\to W$
\emph{preserves the retractions} if $f^*b_W=b_V\Sym^p(f^*)$.
Lemma~\ref{trees} then applies to $f^*$.

\begin{proposition}\label{closure}
If $f$ preserves the retractions, its image and cokernel are
additively realizable. Its kernel need not be, even when $f$
is the linearization of a map of diagrams of finite sets.
\end{proposition}
\begin{proof}
The subdiagrams $\im f^*$ and $\ker f^*$ are closed under the
respective $p$-linear operations. Their restrictions still send
$(x,\ldots,x)$ to $x$. Since $\im f^*\cong(\im f)^*$ and
$\ker f^*\cong(\operatorname{coker}f)^*$, the first assertion
follows from Theorem~\ref{frobenius}.

For the kernel, take the inclusions of the three two-element
subsets of $\{1,2,3\}$ into that set. Linearize over $k$ and
take $f$ to be the augmentation to the constant diagram $k$.
The dual arrows and $f^*$ are pullbacks of functions, so they
preserve pointwise $p$-fold products. The kernel consists of
the inclusions of three lines into
$U=\{x_1+x_2+x_3=0\}\subset k^3$, generated by
\[
           v=e_1-e_2,\qquad w=e_2-e_3,\qquad v+w=e_1-e_3.
\]
On a line the dual of Frobenius is an isomorphism. Hence a
natural splitting would have a component $F:U\to(\Sym^p U^*)^*$
satisfying
$F(u)(P)=P(u)$ for each of these three generators. Taking
$x,y$ dual to $v,w$ gives
\[
  1=F(v+w)(x^{p-1}y)
   =F(v)(x^{p-1}y)+F(w)(x^{p-1}y)=0 .
\]
This proves sharpness of the degree in \eqref{passi} at every
prime. The kernel diagram is the example of Bauer et al.\
\cite[Examples~4.5 and~5.14]{BBOS}.
\end{proof}

\section{Quotient maps and graphic matroids}\label{sec:star}

An outward star has one arrow from the centre to each of finitely
many leaves. Bauer et al.\ \cite[Example~4.6]{BBOS} use computer
algebra to show that the seven quotients of $\F^3$ by its lines
are not additively realizable as a diagram. We give a direct
proof as part of a classification in arbitrary dimension.

Let $(f_i:V\to V_i)_i$ be a finite-dimensional representation
of such a star over $\F$. For each one-dimensional kernel let $v_i$ be its
nonzero vector. Write $M$ for the binary matroid of these
vectors: a subset of the indices is independent if the
corresponding vectors are linearly independent. Repeated vectors
are allowed. Recall that $M$ is \emph{graphic} if the indices
can be identified with the edges of a graph, possibly with
parallel edges, so that the independent sets are exactly the forests.

\begin{samepage}
\begin{criterion}\label{star}
Suppose every arrow has rank at most one or has kernel of
dimension at most one. Then the following are equivalent:
\begin{enumerate}
\item[(i)] The representation is additively realizable.
\item[(ii)] It has a coherent basis.
\item[(iii)] The matroid $M$ is graphic.
\end{enumerate}
Thus the two existence conditions in Theorem~\ref{diagrams}
coincide for these stars.
\end{criterion}
\end{samepage}

\begin{proof}
Suppose (iii) holds. The vertex-edge incidence matrix of the
graph over $\F$, with one row deleted per connected component,
has column matroid $M$. It has full row rank, and each column
has weight one or two.
Any two spanning representations of a given labelled binary
matroid are linearly isomorphic: identify a basis of columns.
For any other column its unique minimal dependence with these
columns specifies its support, and the nonzero coefficients can
only be one. Thus we can choose a basis for the
span of the $v_i$ in which they all have weight at most two,
and extend it to $V$.

For an arrow with a one-dimensional kernel this means that one
basis vector is killed or two have the same image, with no other
independent relation. The distinct nonzero images are a basis of
the image. This also holds for injections and for maps of rank
at most one, the latter because the field is $\F$. Extend these
bases at the leaves to obtain (ii). For (ii)$\Rightarrow$(i),
adjoin a basepoint at every vertex and represent each basis
vector $v$ by $[v]-[0]$ in the resulting linearization.

For (i)$\Rightarrow$(iii), dualize the retraction in
Theorem~\ref{frobenius} at $p=2$. This gives a natural splitting
of the diagonal. Write $\alpha(x\wedge y)=x\otimes y+y\otimes x$.
At the centre the splitting $F$ must satisfy
\begin{equation}\label{line}
      F(v_i)=v_i\otimes v_i+\alpha(v_i\wedge a_i),
                         \qquad a_i\in V .
\end{equation}
Indeed, writing $F_i$ for the splitting at the leaf, we have
\[
 (f_i\otimes f_i)F(v_i)=F_i f_i(v_i)=0,\qquad \del F(v_i)=v_i .
\]
In a basis starting with $v_i$ the first equality confines
$F(v_i)$ to the first row and column; the second fixes the diagonal.

The existence of a splitting satisfying \eqref{line} passes to
matroid minors. Deletion forgets a condition. For contraction by
a nonzero column $v$, let $q:V\to V/\langle v\rangle$ be the
quotient. By \eqref{line}, $(q\otimes q)F(v)=0$, so we may set
\[
 F' q=(q\otimes q)F,\qquad
 \del F'q=q\del F=q .
\]
Applying $q\otimes q$ to \eqref{line} gives the same condition
for each surviving column. Zero columns impose no condition.
If the remaining columns span a proper subspace $U$, choose a
projection $r:V\to U$. Then $(r\otimes r)F|_U$ is a splitting on
$U$ satisfying \eqref{line}. Conversely, extend such a splitting
by sending a basis of a complement to its tensor squares. Thus by
uniqueness of binary representations the condition depends only
on the matroid.

By Tutte's excluded-minor characterization of graphic matroids
in the binary case \cite{Tutte}, it remains to rule out
\[
                   F_7,\qquad F_7^*,\qquad
                   M^*(K_{3,3}),\qquad M^*(K_5).
\]
Here $F_7$ is the Fano matroid, and the star denotes matroid
duality. The same coefficient comparison applies to all four.

Choose basis columns $e_1,\ldots,e_d$ and write
\[
 F(e_i)=e_i\otimes e_i+\alpha\Big(e_i\wedge
                 \sum_{j\ne i}a_{ij}e_j\Big).
\]
For a further column $v=\sum_{i\in S}e_i$ use linearity to
compare $F(v)$ with \eqref{line}. Writing $a=\sum_j b_j e_j$
for the correcting vector at $v$ gives
\begin{equation}\label{outside}
 \begin{aligned}
    a_{ij}&=b_j           &&(i\in S,\ j\notin S),\\
    a_{ij}+a_{ji}&=1+b_i+b_j &&(i,j\in S,\ i\ne j).
 \end{aligned}
\end{equation}
Summing the second equality over the three pairs in a triple $T\subseteq S$
gives
\begin{equation}\label{triangle}
             \sum_{\substack{i,j\in T\\i\ne j}}a_{ij}=1 .
\end{equation}

The table lists the supports of the nonbasis columns. Strings
such as $123$ denote subsets, and $S_i$ in the last row is the
set of the three edges incident with vertex $i$ in $K_4$.
\[
\begin{array}{c|c|l}
 &\text{basis indices}&\text{other supports}\\ \hline
 F_7 & 1,2,3 &12,\ 13,\ 23,\ 123\\
 F_7^* & 1,2,3,4 & 123,\ 124,\ 134\\
 M^*(K_{3,3}) & 1,2,3,4 &12,\ 34,\ 13,\ 24,\ 1234\\
 M^*(K_5) & E(K_4) & S_1,\ S_2,\ S_3,\ S_4
\end{array}
\]
For the second row write the representation as $[I_4\mid C]$.
Its dual matrix $[C^{\mathrm t}\mid I_3]$ has as columns the
seven distinct nonzero vectors of $\F^3$. For the cographic
rows take the edges outside a spanning tree as a basis
and use the fundamental cuts of the tree edges for the remaining
supports. In $K_{3,3}$ leave a $2$ by $2$ rectangle outside the
tree, numbered by rows; in $K_5$ take a star as the tree.

For a fixed $j$, each support avoiding $j$ forces the entries
$a_{ij}$ with $i$ in that support to be equal, by \eqref{outside}.
In the first, third and fourth rows these equalities connect all
indices other than $j$. For the third row the four pairs form a
cycle, and deleting $j$ leaves a path. In the last row the two
stars avoiding the edge $j$ meet and cover all the other edges.
Thus each column is constant off the diagonal. The left side
of \eqref{triangle} is then zero, a contradiction.

For $F_7^*$ the same constancy holds for $j=2,3,4$. Applying
\eqref{triangle} to the three indicated triples leaves
\[
 1=a_{21}+a_{31}
   =(a_{21}+a_{41})+(a_{31}+a_{41})=1+1=0 .
\]
\end{proof}

In dimension three every arrow satisfies the hypothesis of
Theorem~\ref{star}. The only possible excluded minor is $F_7$,
and it occurs exactly when all seven lines occur as kernels.
Since every matroid on the excluded list has at least seven
elements, the same argument gives a coherent basis in arbitrary
dimension whenever the hypotheses of Theorem~\ref{star} hold
and there are at most six arrows.

\section{The ordered tensor in the James construction}\label{sec:james}

Let $Z$ be simply connected. How can we distinguish two lifts
of the same class in $Q(Z)$? We use the James construction twice.
Applied to $\Sigma Z$, it shows that the lifts differ by a sum of
Whitehead products. Applied to $Z$, it gives a homomorphism
\[
 j_Z:P(Z)\longrightarrow A\otimes A,\qquad
             j_Z[x,y]=x\otimes y-y\otimes x .
\]
Thus $j_Z$ remembers the order of the factors. To determine which
tensors occur over a given class, we compare the diagonal map
of Section~\ref{sec:free} with Whitehead's quadratic functor.

\subsection{Quadratic groups}
Let $\gamma:A\to\Gamma(A)$ be the universal homogeneous quadratic
map. Thus $\gamma(nx)=n^2\gamma(x)$ and its cross-effect is bilinear.
We use the homomorphisms
\begin{align*}
 \altmap:\bigwedge\nolimits^2 A&\longrightarrow A\otimes A,
       & \altmap(x\wedge y)&=x\otimes y-y\otimes x,\\
 w:A\otimes A&\longrightarrow\Gamma(A),
       &w(x\otimes y)&=\gamma(x+y)-\gamma(x)-\gamma(y),\\
 d:\Gamma(A)&\longrightarrow A\otimes A,
       &d\gamma(x)&=x\otimes x .
\end{align*}
In particular $dw=1+\tau$, where $\tau$ is transposition.
We shall see that $w$ evaluates a product in the James construction,
whereas $d$ evaluates the homology diagonal.

To describe $\ker d$, write $A[k]=\ker(k:A\to A)$ and,
following Baues and Pirashvili \cite[Lemma~4 and Proposition~5]{BP},
put
\begin{equation}\label{layers}
 \Phi_r(A)=\frac{A[2^r]}{A[2^{r-1}]+2A[2^{r+1}]},\qquad
 \vl(A)=\bigoplus_{r\ge1}\Phi_r(A).
\end{equation}
In a primary decomposition of $A$, the vector space $\Phi_r(A)$
has one basis vector for each cyclic summand of order exactly $2^r$.
For an $\F$-vector space $V$ of finite dimension let
$\TS V=(V\otimes_{\F}V)^\tau$. Its elements are symmetric
bilinear forms on $V^*$. Write
\[
  \inv(A)=\bigoplus_r\TS\Phi_r(A),\qquad
  \alts(A)=\bigoplus_r\bigwedge\nolimits^2_{\F}\Phi_r(A).
\]
Taking diagonals gives an exact sequence
\begin{equation}\label{forms}
       0\longrightarrow\alts(A)\xrightarrow{\ \alpha\ }\inv(A)
             \xrightarrow{\ \del\ }\vl(A)\longrightarrow0,
\end{equation}
where $\alpha(x\wedge y)=x\otimes y+y\otimes x$ and
$\xi(\del B)=B(\xi,\xi)$ on each summand.
Indeed, in a basis the diagonal tensors map to the basis vectors,
and the sums $e_i\otimes e_j+e_j\otimes e_i$ for $i<j$ form a
basis of the kernel. We compare this sequence with the maps $w$
and $d$ above by means of the homomorphism
\begin{equation}\label{rho}
 \rho_A:\alts(A)\longrightarrow\bigwedge\nolimits^2 A,\qquad
 \bar x\wedge\bar y\longmapsto 2^{r-1}(x\wedge y)
                  \quad (x,y\in A[2^r]).
\end{equation}

\begin{lemma}\label{algebra}
For any finitely generated abelian group $A$ the following diagram
is commutative, with exact rows and injective vertical maps:
\begin{equation}\label{algebra-diagram}
\begin{CD}
 0 @>>> \alts(A) @>{\alpha}>> \inv(A) @>{\del}>> \Phi(A) @>>> 0\\
 @. @V{\rho_A}VV @V{\iota_A}VV @V{\kappa_A}VV @.\\
 0 @>>> \bigwedge^2 A @>{\altmap}>> A\otimes A @>{w}>> \Gamma(A)
                       @>>> A/2A @>>> 0 .
\end{CD}
\end{equation}
The last nonzero arrow in the lower row takes $\gamma(x)$ to $x\bmod 2$.
On the summands of index $r$, with $m=2^r$, the vertical maps
are given by \eqref{rho} and
\[
 \iota_r(\bar x\otimes\bar y)=(m/2)(x\otimes y),\qquad
 \kappa_r(\bar x)=m\gamma(x)\qquad (x,y\in A[m]).
\]
For $\iota_r$ we first define the homomorphism on the full tensor
square over $\F$ and then restrict it to the invariant tensors.
Moreover $\im\kappa_A=\ker d$.
\end{lemma}
\begin{proof}
The formula for $\kappa_A$ and the identification of its image
with $\ker d$ are due to Baues and Pirashvili \cite[Lemma~4 and Proposition~5]{BP};
see also \cite[Theorem~3.1]{MMO}. We give the calculation for
finitely generated groups to make the other maps explicit.

Use the decomposition
\[
 \Gamma(C\oplus C')\cong
       \Gamma(C)\oplus\Gamma(C')\oplus(C\otimes C'),
\]
where the last summand is given by the cross-effect
\cite[Section~2.1]{MW}. A homogeneous quadratic map on $\Z$ has
the form $j\mapsto j^2a$. It descends to $\Z/k$ if and only if
\[
 ((j+k)^2-j^2)a=0\quad\text{for all }j
 \quad\Longleftrightarrow\quad k^2a=2ka=0 .
\]
Thus $\Gamma(\Z)\cong\Z$ and $\Gamma(\Z/k)$ is cyclic of order
$\gcd(k^2,2k)$.

Write $A=\bigoplus_i C_i$ in primary cyclic and free summands
and choose a generator $x_i$ of each $C_i$.
On $C_i\otimes C_i$ the map $w$ sends the tensor generator to
twice the quadratic generator. This is injective with cokernel
$C_i/2C_i$. On the pair of ordered summands corresponding to
$i<j$, after identifying the second with the first by transposition,
the map is $(u,v)\mapsto u+v$. Its kernel is precisely the image
of the exterior summand under $\altmap$. This proves exactness
of the lower row. On mixed summands $d$ sends $u$ to $(u,u)$.
Its kernel is the direct sum of the order-two subgroups generated
by $2^r\gamma(x_i)$ for $|C_i|=2^r$, $r\ge1$.

To check independence of representatives, first note that
$m\gamma(x+y)=m\gamma(x)+m\gamma(y)$ on $A[m]$ by bilinearity.
This homomorphism kills $A[m/2]$ by the order formula, and
$m\gamma(2v)=4m\gamma(v)=0$ when $2mv=0$. In the formula for
$\iota_r$, adding $2v$ to $x$ changes the value by $v\otimes my=0$;
a change by $A[m/2]$ also gives zero. The argument applies to either
variable and to the exterior product. All three maps are natural.

A basis of $\Phi_r(A)$ consists of the images of the $x_i$
of order $m$. The maps $\kappa_r$, $\iota_r$ and the restriction
of $\rho_A$ send their respective basis vectors to independent
elements of order two: they occupy distinct cyclic coordinates
or distinct pairs of coordinates. This proves injectivity. Finally
\[
     w\big((m/2)(x\otimes x)\big)=m\gamma(x),\qquad
     w\big((m/2)(x\otimes y+y\otimes x)\big)=0 .
\]
These equalities prove $w\iota_A=\kappa_A\del$. The other square,
$\iota_A\alpha=\altmap\rho_A$, follows since the two ordered tensors
in $\iota_A\alpha(\bar x\wedge\bar y)$ are each killed by two.
\end{proof}

\subsection{The Whitehead homomorphism}
Let $K=K(A,2)$. The universal coefficient theorem identifies
$H^2(Z;A)$ with $\Hom(H_2Z,A)$ since $H_1Z=0$. Let $p:Z\to K$
represent the identity. We use the classical identifications
$H_3K=0$, $H_4K=\Gamma(A)$ \cite[Lemma~2.3]{MW}, normalized by the
complex orientation of $\CP^2\subset K(\Z,2)$. Put
\[
                    \la_Z=p_*:H_4Z\longrightarrow\Gamma(A).
\]
For $f:Z\to Z'$ the two classifying maps to $K(H_2Z',2)$ obtained
by composition represent the same cohomology class. In particular
$\la_{Z'}f_*=\Gamma(f_*)\la_Z$.

The reduced homology diagonal on $Z$ equals $d\la_Z$. Indeed $p$
induces the identity on $H_4$ of the smash squares under the
K\"unneth identifications with $A\otimes A$. On $K$ use the map
$\CP^\infty\to K$ induced by $1\mapsto x$. It sends $[\CP^2]$ to
$\gamma(x)$ and the degree-two generator to $x$. Thus the
$(2,2)$-component of the diagonal of $\gamma(x)$ is
$x\otimes x=d\gamma(x)$, as required.
When this diagonal vanishes, define
\begin{equation}\label{ell}
                  \ell_Z=\kappa_A^{-1}\la_Z:D\to\Phi(A).
\end{equation}

We recall how to read $\la_Z$ from the attaching maps, fixing
the identification used in Section~\ref{sec:symmetries}.

\begin{lemma}\label{whitehead}
There is a natural exact sequence
\begin{equation}\label{certain}
 \pi_4 Z\xrightarrow{h} H_4 Z\xrightarrow{\la_Z}\Gamma(A)
 \longrightarrow\pi_3 Z\xrightarrow{h} H_3 Z\longrightarrow0 .
\end{equation}
Let $L=Z^{(3)}$. Under the canonical identification
$\Gamma(A)\cong\ker(\pi_3L\to H_3L)$, the value of $\la_Z$
on a cellular four-cycle is the sum of the attaching classes of
its four-cells with the coefficients of the cycle.
\end{lemma}
\begin{proof}
This is Whitehead's exact sequence \cite{Whitehead}. To identify
its maps, replace $K$ by the mapping cylinder of $p$ so that
$L\subseteq Z\subseteq K$. For $X=L,Z$ the pair $(K,X)$ is
three-connected, since $X$ is simply connected and $X\to K$
is an isomorphism on $\pi_2$. Thus
\[
 H_4(K,X)\xrightarrow[\cong]{h^{-1}}\pi_4(K,X)
             \xrightarrow[\cong]{\partial}\pi_3X .
\]
The second isomorphism uses $\pi_4K=\pi_3K=0$. Under this
identification the homology boundary is the Hurewicz map of $X$,
by naturality of relative Hurewicz. Taking $X=Z$ gives \eqref{certain} from
$H_4Z$ to the right, since $H_3K=0$. The map out of $\Gamma(A)$
takes $\gamma(x)$ to $x\eta_2$: a sphere representing $x$
extends across $\CP^2$ in $K$, and the attaching map of its top
cell is the Hopf map $\eta_2$. This also gives naturality.

For $X=L$ we have $H_4L=0$, giving the stated identification
of $\Gamma(A)$. By naturality for $(Z,L)\to(K,L)$, the composite
\[
 H_4Z\longrightarrow H_4(Z,L)
   \xrightarrow[\cong]{h^{-1}}\pi_4(Z,L)
   \xrightarrow{\partial}\pi_3L
\]
is $\la_Z$ under this identification. The pair $(Z,L)$ is
three-connected and relative Hurewicz sends each characteristic
disk to the class of its cell. Taking boundaries gives the
attaching formula. If $\la_Z(z)=0$, the corresponding
relative homotopy class lifts to $\pi_4Z$. Its Hurewicz image
is $z$ since $H_4Z\to H_4(Z,L)$ is injective. Conversely,
$p_*$ kills spherical classes as $\pi_4K=0$.
\end{proof}

For a suspension $Z$ the reduced diagonal is nullhomotopic.
Consequently $\la_Z$ has image in $\ker d=\im\kappa_A$. By
exactness in \eqref{certain}, $\ell_Z$ induces an isomorphism
\begin{equation}\label{spherical}
          H_4Z/h(\pi_4Z)\ \xrightarrow{\ \cong\ }\
                  \im\ell_Z\subseteq\Phi(A).
\end{equation}
Thus a class $z\in H_4Z$ is spherical if and
only if $\ell_Z(z)=0$. In Section~\ref{sec:natural} this will say that all
the forms associated to $z$ are alternating.

\subsection{Two James filtrations}
Write $J_k W$ for the words of length at most $k$ in the James
construction $JW$. We use the equivalence $JW\simeq\Omega\Sigma W$
and the quotients $J_kW/J_{k-1}W=W^{\wedge k}$
\cite{Hatcher,James}. Under this equivalence the inclusion of
words of length one is adjoint to the identity of $\Sigma W$.
It therefore induces suspension on homotopy groups.

\begin{proposition}\label{james}
There is a natural homomorphism $j_Z:P(Z)\to A\otimes A$ for which
the following diagram has exact rows and the square with horizontal
arrows $E_Z$ and $w$ is a pullback:
\begin{equation}\label{crit}
\begin{CD}
 0 @>>> \bigwedge^2 A @>{\br}>> P(Z) @>{E_Z}>> Q(Z) @>>>0\\
 @. @| @V{j_Z}VV @V{-\la_Z h_Z}VV @.\\
 0 @>>> \bigwedge^2 A @>{\altmap}>> A\otimes A @>{w}>> \im w @>>>0 .
\end{CD}
\end{equation}
More precisely, the image of $(h_Z E_Z,j_Z)$ in $D\oplus(A\otimes A)$ is
\begin{equation}\label{ordered}
            \{(z,t):\la_Z(z)+w(t)=0\}.
\end{equation}
In particular $h_Z$ is onto if the reduced homology diagonal is zero.
\end{proposition}
\begin{proof}
\emph{The kernel of suspension.}
Put $X=\Sigma Z$. As $X$ is two-connected, we may compute with
a model having no positive-dimensional cells below dimension three.
The relative cells of $(JX,X)$ start in dimension six; those of
$(JX,J_2X)$ start in dimension nine. Hence
\[
 \pi_6(JX,X)\xrightarrow[\cong]{h} H_6(JX,X)
       \cong\widetilde H_6(X\wedge X)\cong A\otimes A .
\]
The homotopy sequence of this pair gives
\[
     A\otimes A\longrightarrow P(Z)\xrightarrow{E_Z}Q(Z)\to0 .
\]
To identify the first map, recall that $J_2X$ is the pushout of
$X\vee X\to X\times X$ along the fold $X\vee X\to X$.
Represent $x,y\in A$ by three-spheres. The relative top cell of
$S^3\times S^3$ maps to $x\otimes y$, and its boundary after folding
is $[x,y]$. Each square $[x,x]$ is zero, since the fold on
$S^3\vee S^3$ extends over the product by multiplication in $S^3$.
Thus the boundary factors through $\br:\bigwedge^2 A\to P(Z)$,
up to the common sign of the relative product cells. We fix the
bracket convention by adjunction below; the image of the boundary
does not depend on this convention.

\emph{The ordered tensor.}
It remains to see whether there are any further relations among
the Whitehead products. For this we pass to the adjoints of the
maps $S^5\to\Sigma Z$ and use $JZ$ in place of $JX$. Choose a CW
model with a single vertex and no one-cells. The relative cells
of $(JZ,J_2Z)$ start in dimension six, so $J_2Z\to JZ$ induces
an isomorphism on $H_4$. Homology suspension, followed by the
inverse suspension isomorphism, retracts $H_i(JZ)$ onto
$H_iZ$ for $i=3,4$. The exact sequence of $(J_2Z,Z)$ thus gives
\begin{equation}\label{length}
       H_4(JZ)\cong H_4Z\oplus\widetilde H_4(Z\wedge Z)
                     \cong D\oplus(A\otimes A).
\end{equation}
The second projection is induced by the quotient $J_2Z\to Z\wedge Z$.
The exterior product of $x,y\in H_2Z$ maps under $Z\times Z\to J_2Z$
to the Pontryagin product $xy$, which projects to $x\otimes y$.
Its first coordinate is zero: evaluation of a concatenation
of loops factors through the pinch of the suspension followed
by the two suspended projections, both of which kill cross
products of positive-dimensional classes. Thus the splitting
in \eqref{length} is natural over $\Z$.

Since the relative cells of $(JZ,Z)$ start in dimension four,
$JZ$ is simply connected and $H_2Z\to H_2(JZ)$ is an isomorphism.
For $u\in P(Z)$ let $\hat u\in\pi_4(JZ)$ be its adjoint.
By adjunction and naturality of Hurewicz under suspension, the
first component of $h(\hat u)$ is $h_ZE_Zu$. Define $j_Zu$ by
\[
                h(\hat u)=(h_ZE_Zu,j_Zu)
                     \quad\text{in \eqref{length}} .
\]
We choose the sign of the
Whitehead product so that its adjoint is the Samelson product
of the adjoints in the given order. Its Hurewicz
image is the graded commutator $xy-yx$. Indeed the two sphere
classes are primitive and inversion negates them.
Expanding the commutator on $S^2\times S^2$ therefore gives
$xy-xy-yx+xy=xy-yx$, with no sign from interchanging classes
of degree two. The quotient onto the smash product is an
isomorphism on $H_4$, so this calculates the Hurewicz image
of the Samelson product. In particular $j_Z\br=\altmap$ and
$\br$ is injective.

\emph{The relation between the coordinates.}
By \eqref{certain} applied to $JZ$, a class in \eqref{length} is
spherical precisely when its classifying image in $\Gamma(A)$
vanishes. On the first summand the classifying map induces $\la_Z$.
On the second it induces $w$. Indeed the map from $S^2\times S^2$
representing the product $xy$ classifies the sum of the two
degree-two classes with coefficients $x,y$. The top class maps
to $\gamma(x+y)-\gamma(x)-\gamma(y)$: apply the same classifying
map on $\CP^\infty\times\CP^\infty$ to the diagonal of $[\CP^2]$
and subtract the two contributions on the axes. This proves
\eqref{ordered}. In particular $\la_Z h_Z$ takes values in $\im w$.

Given $v\in Q(Z)$ and $t\in A\otimes A$ with $w(t)=-\la_Zh_Z(v)$,
choose any $u_0$ over $v$. Then $t-j_Zu_0$ has a unique expression
$\altmap(\xi)$ by Lemma~\ref{algebra}. The class $u_0+\br(\xi)$ is the
unique lift of $v$ with second coordinate $t$. This is the pullback
assertion. Finally, when $d\la_Z=0$, Lemma~\ref{algebra} gives
$\im\la_Z\subseteq\im\kappa_A\subseteq\im w$. Equation~\eqref{ordered}
now proves surjectivity of $h_Z$.
\end{proof}

\section{The section on double suspensions}\label{sec:natural}

Let $Z=\Sigma Y$ and identify $A$ with $H_1Y$ and $D$ with
$H_3Y$. By the pullback in \eqref{crit}, to construct a section
it suffices to prescribe its composite with $j_Z$. In view of
\eqref{algebra-diagram} and $\la_Z=\kappa_A\ell_Z=-\la_Z$, we
are led to look for a natural map $\tens_Y$ making the following
diagram commute:
\[
\begin{CD}
 H_3Y @>{\tens_Y}>> \inv(A)\\
 @|                    @VV{\del}V\\
 H_3Y @>{\ell_{\Sigma Y}}>> \Phi(A).
\end{CD}
\]
The assignment $x\mapsto x\otimes x$ lifts a vector in
$\Phi_r(A)$ naturally but not additively in general. Extending it
linearly from a basis restores additivity at the expense of
naturality. The cup product on $Y$ supplies both.

\subsection{Cup products with the Bockstein}
For $m=2^r$ let
\[
  \beta_m:H^1(Y;\Z/m)\to H^2(Y;\Z)
\]
be the connecting map for
$0\to\Z\xrightarrow{m}\Z\to\Z/m\to0$.
For $z\in H_3Y$ write
\begin{equation}\label{pair}
 B_{r,z}(x,y)=
    \langle\bar x\smile\overline{\beta_m y},\bar z\rangle ,
                      \qquad x,y\in H^1(Y;\Z/m).
\end{equation}
There is a natural map
\begin{equation}\label{res}
 R_r:H^1(Y;\Z/m)=\Hom(A,\Z/m)\longrightarrow\Phi_r(A)^*,
                  \qquad R_r(x)(\bar a)=x(a)\bmod 2 .
\end{equation}
Indeed $x$ is even on $A[m/2]$ and on $2A[2m]$. To lift a
functional on $\Phi_r(A)$, choose primary cyclic generators.
Send the generators of order $m$ to $0$ or $1$ in $\Z/m$
as prescribed by the functional and send all others to zero.
This proves surjectivity of $R_r$.

\begin{lemma}\label{pairing}
The pairing \eqref{pair} is symmetric and factors through $R_r$
in both variables. The resulting tensors define a natural
homomorphism $\tens_Y:H_3Y\to\inv(A)$.
\end{lemma}
\begin{proof}
Let $X,X'$ be integral cochains lifting cocycles representing
$x,y$, respectively. Write $\delta X=mD_x$ and $\delta X'=mD_y$.
If $c$ is an integral cycle representing $z$, then
\[
 0=\frac{1}{m}\langle\delta(X\smile X'),c\rangle
   =\langle D_x\smile X'-X\smile D_y,c\rangle .
\]
After reduction modulo two, graded commutativity in cohomology
gives $B_{r,z}(x,y)=B_{r,z}(y,x)$. The use of an integral cycle
before division by $m$ is essential.

Suppose $R_r(x)=0$. Then $\bar x$ vanishes on $A[m]$. On
each cyclic summand of order divisible by $2m$ and on each free
summand, $\bar x$ lifts to $\Z/2m$; it vanishes on odd torsion.
Choose such a lift $\widetilde x:A\to\Z/2m$ and let $x'$ be its
reduction modulo $m$. Then $\bar x'=\bar x$ and the cochain
definition gives $\beta_m x'=2\beta_{2m}\widetilde x$. Hence
\[
             B_{r,z}(x,y)=B_{r,z}(x',y)=B_{r,z}(y,x')=0 .
\]
This proves the factorization. The resulting form on
$\Phi_r(A)^*$ is a tensor fixed by transposition. For $g:Y\to Y'$,
evaluation on two characters on $Y'$ gives
$B_{r,g_*z}(x,y)=B_{r,z}(g^*x,g^*y)$.
Together with \eqref{res} this is the asserted covariance of
the tensor. Additivity follows from evaluation on homology.
\end{proof}

It remains to compare the diagonal with $\ell_{\Sigma Y}$.
The following calculation for cyclic groups will also be used
in proving uniqueness. Let $C_m=\Z/m$ for any $m>1$, and let
$x_m\in H^1(BC_m;\Z/m)$ be the identity character. The class
$u_m=\beta_m x_m$ generates $H^2(BC_m;\Z)$ and $u_m^2$ generates
$H^4(BC_m;\Z)$ by periodicity \cite[Chapter~VI]{Brown}.
Multiplying an integral lift of $x_m$ by a cocycle for $u_m$ gives
\[
             \beta_m\big(x_m\smile(u_m\bmod m)\big)=u_m^2 .
\]
Since $H_2(BC_m)=0$ and $H_3(BC_m)=\Z/m$, it follows that
\begin{equation}\label{cyclicunit}
 \langle x_m\smile(u_m\bmod m),c\rangle
             \text{ is a unit in }\Z/m
\end{equation}
for any generator $c$ of $H_3(BC_m)$. Indeed the character of
$H_3(BC_m)$ on the left has order $m$.

\begin{lemma}\label{diagonallemma}
Under the suspension identifications,
\begin{equation}\label{diag}
                    \del\tens_Y=\ell_{\Sigma Y}.
\end{equation}
\end{lemma}
\begin{proof}
Both sides are natural with values in the additive functor
$\Phi(A)$. The abelianization map $Y\to BA=K(A,1)$ induces the
identity on $A$, so it is enough to work on $BA$. As projections
onto the cyclic $2$-primary summands detect $\Phi(A)$, we need
only consider $BC$ for $C=C_m$, $m=2^r$.
By \eqref{cyclicunit} the left side of \eqref{diag} is nonzero
on a generator of $H_3(BC)$.
For the right side use the exact sequence
\[
 \Z/m=H_4(\Sigma BC)\xrightarrow{\la_{\Sigma BC}}
   \Gamma(C)\longrightarrow\pi_3(\Sigma BC)
                 \longrightarrow H_3(\Sigma BC)=0 .
\]
By the calculation of Brown and Loday \cite{BL}, or the Hopf
fibration argument in \cite[Lemma~3.1]{MW}, the third homotopy
group is $C\otimes C=\Z/m$. Since $\Gamma(C)=\Z/2m$, the image
of $\la_{\Sigma BC}$ has order two. It is generated by
$m\gamma(1)=\kappa_r(\bar 1)$. The right side of \eqref{diag}
is thus nonzero on the same generator, proving the equality.
\end{proof}

\begin{proof}[Existence in Theorem~\ref{A}]
For $v\in Q(Z)$ define $s_Y(v)$ by the two equations
\begin{equation}\label{section}
       E_Zs_Y(v)=v,\qquad
       j_Zs_Y(v)=\iota_A\tens_Y(h_Zv).
\end{equation}
The proposed second coordinate satisfies the relation in
Proposition~\ref{james}, since
\[
       w\iota_A\tens_Y=\kappa_A\del\tens_Y=\la_Z=-\la_Z
                       \qquad (2\la_Z=0).
\]
Thus there is exactly one solution for each $v$. Explicitly,
choose any $u\in P(Z)$ with $E_Zu=v$. Then
\[
 s_Y(v)=u-\br\,\altmap^{-1}\big(j_Zu-\iota_A\tens_Y(h_Zv)\big).
\]
Here $\altmap^{-1}$ is defined only on $\ker w$. Replacing $u$ by
$u+\br(\xi)$ changes the correction by precisely $\br(\xi)$.
In particular the formula involves no division by two. The sum of
two solutions solves the equations for the sum, so $s_Y$ is a
homomorphism. For $g:Y\to Y'$ naturality of $j$, $h$ and $\tens$
shows that $P(\Sigma g)s_Y(v)$ and $s_{Y'}Q(\Sigma g)(v)$
satisfy the same two equations. This proves naturality.
\end{proof}

\subsection{Uniqueness of the natural section}
Cyclic groups detect the diagonal but cannot detect the difference
between two sections: the exterior square of a cyclic group is
zero. We therefore test on pairs of cyclic groups.

\begin{proof}[Uniqueness in Theorem~\ref{A}]
Put $F(Y)=Q(\Sigma Y)$. By \eqref{basic} it suffices to show that
every natural additive transformation
\[
                 u_Y:F(Y)\longrightarrow\bigwedge\nolimits^2H_1Y
\]
is zero. As above, the abelianization map reduces the question
to $BA$. Write $A$ as a direct sum of infinite cyclic and primary
cyclic groups. Each coordinate of $\bigwedge^2A$ is detected by
projection onto two distinct summands $C,C'$, so it suffices to
consider $BC\times BC'$.

Let $W=BC\wedge BC'$. The two projections and the quotient
$q:BC\times BC'\to W$ give an isomorphism
\[
       F(BC\times BC')\cong F(BC)\oplus F(BC')\oplus F(W).
\]
Indeed, pinching the suspension of the product and applying
these three maps gives the usual suspension splitting: the map
is an isomorphism on reduced homology by the split sequence of
the pair $(BC\times BC',BC\vee BC')$. After two more suspensions
the wedge maps isomorphically to the product on $\pi_6$, since
the relative cells start in dimension eight.
By naturality on the two axes $u_{BC\times BC'}$ vanishes on
the first two summands. Thus $u_{BC\times BC'}=u^\times F(q)$
for a map $u^\times:F(W)\to C\otimes C'$ natural in $C$ and $C'$.

As the second homology of a cyclic group vanishes, the K\"unneth
formula gives $H_2W=C\otimes C'$ and $H_3W=\Tor_1^\Z(C,C')$.
Whitehead's sequence for the four-connected space $\Sigma^3 W$
\cite[Theorem~2.4 and p.~572]{MW} gives an exact sequence
\begin{equation}\label{cross}
 (C\otimes C')/2\xrightarrow{\eta_5^*}
          F(W)\xrightarrow{h} \Tor_1^{\Z}(C,C')\longrightarrow0 .
\end{equation}
Here $\eta_5^*$ is precomposition with the suspended Hopf map.
For $C=C'=\Z$ we have $W\simeq S^2$, so $u^\times$ maps
$\pi_6 S^5=\Z/2$ to $\Z$ and is zero. For arbitrary $C,C'$, the
quotients $\Z\to C$, $\Z\to C'$ induce a surjection on the left
term of \eqref{cross}. Naturality therefore forces $u^\times$ to
vanish on $\ker h$.

It remains to treat cyclic groups whose orders are powers of the
same prime, since otherwise the Tor term vanishes.
Interchanging the factors if necessary, write $C=C_m$ and
$C'=C_n$ with $n\mid m$. Let $d:BC_m\to BC_m\times BC_n$ be
the graph of reduction. We claim that $qd$ maps $H_3(BC_m)$
onto $H_3W\cong\Z/n$. In fact the external product
$(u_m\bmod n)\times x_n$ defines a class on the smash product.
The character $x_n$ pulls back along reduction to $x_m\bmod n$.
Thus in cohomology with $\Z/n$ coefficients,
\[
 (qd)^*\big((u_m\bmod n)\times x_n\big)
    =(u_m\bmod n)\smile(x_m\bmod n)
    =\big(x_m\smile(u_m\bmod m)\big)\bmod n.
\]
By \eqref{cyclicunit} this evaluates to a unit on a generator,
proving the claim.

By Proposition~\ref{james}, $F(BC_m)\to H_3(BC_m)$ is onto.
Thus $F(qd)$ maps onto the last term of \eqref{cross} after
composition with $h$. But
\[
              u^\times F(qd)=u_{BC_m\times BC_n} F(d)=0
\]
by naturality, since $\bigwedge^2 C_m=0$. Together with the
vanishing on $\ker h$ this proves uniqueness.
\end{proof}

\subsection{Changing the desuspension}\label{sec:change}
Suppose $e:\Sigma Y\simeq Z$. For $i\ge2$ let $e_i:H_{i-1}Y\to H_i Z$
denote the isomorphism given by suspension followed by $e_*$. Define
\[
       T_{Y,e}=\inv(e_2)\tens_Y e_4^{-1}:D\longrightarrow\inv(A).
\]
Here $\inv(e_2)$ is induced on each invariant tensor square by
$\Phi_r(e_2)\otimes\Phi_r(e_2)$. Naturality of $j$ and $h$ for $e$
and \eqref{section} imply
\begin{equation}\label{transport}
          j_Zs_{Y,e}=\iota_A T_{Y,e}h_Z,\qquad
          \del T_{Y,e}=\ell_Z .
\end{equation}
Thus $Z$ determines the diagonal. The remaining entries determine
the section, and the section determines them.

\begin{lemma}\label{parameters}
For a suspension $Z$ there are injections
\begin{equation}\label{twoinclusions}
 \sset(Z)\ \lhook\joinrel\longrightarrow\
 \{T\in\Hom(D,\inv(A)):\del T=\ell_Z\}
 \ \lhook\joinrel\longrightarrow\ \operatorname{Sec}(E_Z)
\end{equation}
whose composite is the inclusion into the set of all sections.
They send $s_{Y,e}$ to $T_{Y,e}$ and $T$ to the unique section
$\sigma_T$ with $j_Z\sigma_T=\iota_A T h_Z$, respectively.
If $T-T'=\alpha v$ for $v:D\to\alts(A)$, then
\begin{equation}\label{difference}
             \sigma_T-\sigma_{T'}=\br\circ\rho_A\circ v\circ h_Z .
\end{equation}
\end{lemma}
\begin{proof}
If $\del T=\ell_Z$, then
$w\iota_A T=\kappa_A\ell_Z=\la_Z=-\la_Z$. Thus \eqref{crit}
gives a unique $\sigma_T$ as claimed. By \eqref{forms},
$T-T'=\alpha v$ for a unique $v$. Hence
\[
 \begin{aligned}
 j_Z(\sigma_T-\sigma_{T'})
   &=\iota_A(T-T')h_Z=\iota_A\alpha v h_Z\\
   &=\altmap\rho_A v h_Z=j_Z\br\rho_A v h_Z .
 \end{aligned}
\]
Both maps compared take values in $\ker E_Z$, on which $j_Z$
is injective. This proves \eqref{difference}. Since $h_Z$ is
onto and $\iota_A$ is injective, $\sigma_T$ determines $T$.
In particular \eqref{transport} makes the first assignment well
defined and the composite is the inclusion.
\end{proof}

For example, if $A\cong(\Z/2)^2$ with basis $e_1,e_2$, a change
of the off-diagonal entry on $z$ changes the section by $[e_1,e_2]$
on every class over $z$.

For $Z_0=\Sigma(\mathbb{RP}^3\vee\mathbb{RP}^3)$ the three sets
in \eqref{twoinclusions} have
cardinalities $3$, $4$ and $16$, respectively (Example~\ref{three}).
The first inclusion concerns the cup products that can occur on
a desuspension. To study invariant sections we shall need the
second inclusion as well.

\subsection{Maps preserving a section}
The preceding calculation also detects when a map between
suspensions preserves the chosen sections.
\begin{proposition}\label{maps}
Let $f:\Sigma Y\to\Sigma Y'$ be any map. Write
$f_i:H_{i-1}Y\to H_{i-1}Y'$ for the induced homology maps under
the suspension isomorphisms. Then
\[
   P(f)s_Y=s_{Y'}Q(f)
   \quad\Longleftrightarrow\quad
   \inv(f_2)\tens_Y=\tens_{Y'}f_4 .
\]
The difference on the right takes values in $\im\alpha$.
If it is nonzero, $f$ is not homotopic to a suspension.
\end{proposition}
\begin{proof}
Put $A'=H_1Y'$. The two maps on the left agree after composition
with $E_{\Sigma Y'}$. By naturality of $j$ and \eqref{section},
\[
 j_{\Sigma Y'}\big(P(f)s_Y-s_{Y'}Q(f)\big)=
      \iota_{A'}\big(\inv(f_2)\tens_Y-\tens_{Y'}f_4\big)h_{\Sigma Y}.
\]
Now $j_{\Sigma Y'}$ is injective on $\ker E_{\Sigma Y'}$,
$\iota_{A'}$ is injective, and $h_{\Sigma Y}$ is onto.
The two diagonals agree by naturality of \eqref{ell}.
The last assertion follows from Theorem~\ref{A}.
\end{proof}

\begin{example}
Preserving the section does not suffice for desuspension.
Write $Z=S^2\vee S^4=\Sigma(S^1\vee S^3)$ and let $i_j$ denote
the summand inclusions. Take $f$ with $fi_2=i_2$ and
$fi_4=i_4+i_2\eta_2\eta_3$, where $\eta_2:S^3\to S^2$ is the
Hopf map and $\eta_3=\Sigma\eta_2$. This is a homology equivalence,
hence a homotopy equivalence. It preserves the section since
$\bigwedge^2H_2 Z=0$. The composite with the inclusion of $S^4$
and projection to $S^2$ is nonzero: the Hopf fibration induces an
isomorphism on $\pi_4$ and $\eta_3$ generates $\pi_4 S^3$.
If $f$ were a suspension, this composite would be a suspension
of a map $S^3\to S^1$, which is impossible.
\end{example}

\subsection{The comultiplication of a suspension}
Let $\nu_Y:\Sigma Y\to\Sigma Y\vee\Sigma Y$ be the pinch map.
A map $f:\Sigma Y\to\Sigma Y'$ is a co-$H$-map if
$\nu_{Y'} f\simeq(f\vee f)\nu_Y$. We show that the section
depends only on the comultiplication carried by a presentation.

\begin{proposition}\label{coH}
Every co-$H$-map $f:\Sigma Y\to\Sigma Y'$ preserves the sections
of Theorem~\ref{A}. In particular, if two presentations of $Z$
give homotopic maps $(e\vee e)\nu_Y e^{-1}:Z\to Z\vee Z$, then
they give the same element of $\sset(Z)$.
\end{proposition}
\begin{proof}
Work over $\F$ and write $V=\widetilde H_*(Y';\F)$. For the
adjoint $\hat f:Y\to\Omega\Sigma Y'$ write
\[
 (\hat f)_*(c)=\sum_{j\ge1}a_j(c),\qquad a_j(c)\in V^{\otimes j}
             \quad(c\in\widetilde H_*(Y;\F)),
\]
using the James tensor algebra description
\cite[Proposition~3C.8 and Theorem~4J.1]{Hatcher}.
Homology suspension kills products, so $a_1$ is the desuspension
of $f_*$. We claim that $a_1$ preserves the reduced diagonal.

Let $j_1,j_2$ be the two wedge inclusions and $V_1,V_2$ the
corresponding copies of $V$. By adjunction the co-$H$ identity
becomes
\[
 (\Omega\nu_{Y'})\hat f\simeq
       ((\Omega j_1)\hat f)\cdot((\Omega j_2)\hat f),
\]
where the dot denotes loop multiplication. The adjoint of
$\nu_{Y'}$ is itself the product of the adjoints of $j_1,j_2$.
Hence in the tensor algebra on $V_1\oplus V_2$ we have
\[
   \bar\Delta v=\sum v'\otimes v''
   \quad\Longrightarrow\quad
   (\Omega\nu_{Y'})_*v=v_1+v_2+\sum v'_1v''_2 .
\]
By multiplicativity only $a_1$ and $a_2$ contribute in length
two. The mixed terms on $c$ are
\[
 \begin{array}{c|cc}
    &V_2\otimes V_1 & V_1\otimes V_2\\ \hline
    \text{left}& a_2(c)& a_2(c)+\bar\Delta a_1(c)\\
    \text{right}&0 &(a_1\otimes a_1)\bar\Delta c .
 \end{array}
\]
On the right, all letters in $V_1$ precede those in $V_2$.
The first column therefore gives $a_2=0$, and the second gives
$\bar\Delta a_1=(a_1\otimes a_1)\bar\Delta$.

Dually the desuspended pullback preserves positive-degree cup
products over $\F$. It takes a character $x$ to $xf_2$ and
commutes with reduction and, up to sign, the integral Bockstein.
The sign disappears modulo two. Thus \eqref{pair} gives
\[
 B^{Y'}_{r,f_4 z}(x,y)=B^Y_{r,z}(xf_2,yf_2),\qquad
 \tens_{Y'}f_4=\inv(f_2)\tens_Y .
\]
Apply Proposition~\ref{maps}, taking $f=(e')^{-1}e$ for the last
assertion.
\end{proof}

\section{The action of self-homotopy equivalences}\label{sec:symmetries}

A presentation of $Z$ gives a section $\sigma_T$, but not every
section has this form. For the four-complexes considered below,
self-equivalences acting trivially on homology already force the
tensor of an invariant section to factor through $H_4Z$. When
$H_2Z\cong(\Z/2^r)^d$, the resulting tensor takes values in
$\iota_A\inv(A)$. With summands of different orders this can fail
(Section~\ref{sec:mixed}).

\subsection{Realizing maps on homology}
Write $M(B,i)$ for a simply connected Moore space with reduced
homology $B$ concentrated in degree $i\ge2$. Since arrows of
a diagram need not be invertible, we use the following mapping
version of the classification of simply connected four-complexes
\cite{Baues,WhiteheadFour}.

\begin{lemma}\label{four}
Let $Z,Z'$ be simply connected finite complexes of dimension at
most four, with free third homology. Homomorphisms
$u_i:H_i Z\to H_i Z'$ for $i=2,3,4$ are induced by a based
map if and only if
\[
                 \Gamma(u_2)\la_Z=\la_{Z'}u_4 .
\]
If the $u_i$ are isomorphisms the map is a homotopy equivalence.
\end{lemma}
\begin{proof}
Necessity is naturality. For sufficiency put $b_3=\rk H_3Z$ and
choose bases of $H_3Z$ and $D=H_4 Z$. The latter is free, being a subgroup of the
cellular four-chains. Write the basis of $D$ as $d_1,\ldots,d_k$.
Use the model $M=M(A,2)$ obtained from a wedge of two-spheres
by attaching one three-cell for each finite cyclic summand of
$A$, with attaching degree equal to its order on the corresponding
sphere. By \eqref{certain}, $\Gamma(A)\cong\pi_3 M$.
Form
\[
       L=M\vee\bigvee^{b_3} S^3,\qquad
       X=L\cup_{\lambda_Z(d_1),\ldots,\lambda_Z(d_k)}
                        \bigcup_{j=1}^k e_j^4 ,
\]
using the inclusion $M\to L$ for every attaching map.
All the attaching classes are zero on $H_3$ because they
factor through $M$. Consequently the relative four-cells lift
uniquely to a basis $\widetilde d_j$ of $H_4 X$, and
$H_3L\to H_3X$ is an isomorphism. By Lemma~\ref{whitehead}
we have $\la_X(\widetilde d_j)=\la_Z(d_j)$.

We construct a map $X\to Z'$ with the specified effect on homology.
Realize $u_2$ on the two-spheres by the Hurewicz isomorphism.
Each required multiple is zero in $\pi_2 Z'$, so these maps extend
over $M$. Choose maps on the other summands of $L$ by surjectivity
of $\pi_3 Z'\to H_3 Z'$. The image of the $j$th attaching element
under the resulting map is the image of
$\Gamma(u_2)\la_Z(d_j)=\la_{Z'}u_4(d_j)$ in $\pi_3 Z'$, which
vanishes by \eqref{certain}. Choose extensions over all the disks.

If the resulting map sends $\widetilde d_j$ to $d'_j$, naturality
gives $\la_{Z'}(u_4(d_j)-d'_j)=0$. By \eqref{certain} this
difference is spherical. Pinch a four-sphere out of the interior
of the $j$th disk and map it to a representative of this difference.
The pinch is relative to the boundary and adds just this class to
$d'_j$, leaving the other generators unchanged. Repeating for all
$j$ gives a map with the prescribed effect on homology. With
$Z'=Z$ and $u_i=\id$ this construction gives a homology
equivalence $X\to Z$, hence a homotopy equivalence.
Composing with its homotopy inverse proves sufficiency. The
last assertion follows by the same homology criterion.
\end{proof}

\subsection{The action on sections}
Let $f:Z\to Z$ be a based homotopy equivalence and let
$f_A,f_D$ be its actions on $A=H_2 Z$ and $D=H_4 Z$. By
\eqref{transport}, replacing $e$ by $fe$ sends the section
$s$ to $P(f)sQ(f)^{-1}$ and its tensor $T$ to
\begin{equation}\label{action}
                T\longmapsto\inv(f_A)T f_D^{-1}.
\end{equation}
The same formula applies to $\sigma_T$ for every $T$ in the
middle set of \eqref{twoinclusions}, whether or not $T$ is
realized. Indeed, applying $j_Z$ to $P(f)\sigma_T Q(f)^{-1}$
gives $\iota_A\inv(f_A)Tf_D^{-1}h_Z$. In particular, consider
\begin{equation}\label{actiondiagram}
\begin{CD}
 Q(Z) @>{h_Z}>> D @>{T}>> \inv(A)\\
 @V{Q(f)}VV @V{f_D}VV @VV{\inv(f_A)}V\\
 Q(Z) @>{h_Z}>> D @>{T}>> \inv(A).
\end{CD}
\end{equation}
The left square commutes by naturality. By the injectivity in
Lemma~\ref{parameters}, the right square commutes if and only if
$P(f)\sigma_T=\sigma_T Q(f)$.
In a basis of $\Phi_r(A)$ the tensor action of $g=\Phi_r(f_A)$ is
$B\mapsto gBg^{\mathrm t}$. In particular its diagonal is
$g\,\del B$, since the off-diagonal terms cancel in pairs over $\F$.

For Lemma~\ref{pinchkernel} and Proposition~\ref{tensorcriterion}
let $Z$ be a simply connected finite four-complex homotopy
equivalent to a suspension, with $H_3Z$ free of rank $b_3$
and $D=H_4Z\ne0$. Put $\bar D=D/2D$ and let
$\bar\ell:\bar D\to\Phi(A)$ be induced by $\ell_Z$.
If $D=0$, Lemma~\ref{parameters} already gives a unique induced
section, necessarily invariant.

\subsection{Self-equivalences inducing the identity on homology}
Lemma~\ref{four} describes the image of the action on homology;
see also Benkhalifa \cite[Theorem~3.5]{Benk}. We use elements of
the kernel obtained by pinching a sphere off a four-cell. Their
effect on $Q(Z)$ depends on the following Moore space calculation.

Write $\eta_i=\Sigma^{i-2}\eta_2$ for the suspended Hopf map
and $M_j=M(\Z/2^r,j-1)$ for $j\ge3$ and $r\ge1$.
By Amelotte, Cutler and So \cite[Lemma~2.2(ii),(iii)]{ACS},
\begin{equation}\label{moore}
 \pi_4 M_3\xrightarrow[\cong]{\Sigma}\pi_5 M_4
           \xrightarrow[\cong]{\Sigma}\pi_6 M_5,\qquad
 \pi_4 M_3\cong
 \begin{cases}
     \Z/4,&r=1,\\
     \Z/2\oplus\Z/2,&r>1 .
 \end{cases}
\end{equation}

\begin{lemma}\label{pinchkernel}
If $\sigma$ is an invariant additive section, $j_Z\sigma$ vanishes
on $\ker h_Z$.
\end{lemma}
\begin{proof}
Replace $Z$ by the model of Lemma~\ref{four}, transporting
$\sigma$ along the equivalence. Its three-skeleton is
\[
           L=M(A,2)\vee\bigvee^{b_3} S^3 ,
\]
where $M(0,2)$ is a point. The four-cells have zero cellular
boundary. Write
$i:L\to Z$ for the inclusion. We claim that
\begin{equation}\label{surjpinch}
 \ker h_Z=\{\,\Sigma^2(i\beta):\beta\in\pi_4 L\,\}
                      \subseteq Q(Z).
\end{equation}
Indeed $(\Sigma^2 Z,\Sigma^2 L)$ has only relative six-cells,
so the pair is five-connected with simply connected subspace and
its degree-six Hurewicz map is an isomorphism. The map from
$H_6(\Sigma^2 Z)$ to relative homology is also an isomorphism:
$H_4L=0$ and $H_3L\to H_3Z$ is an isomorphism. The homotopy
sequence of the pair therefore identifies $\ker h_Z$ with the
image of $\pi_6(\Sigma^2 L)$.

The double suspension $\pi_4 L\to\pi_6(\Sigma^2 L)$ is onto.
In the target the wedge inclusions generate, since the relative
cells of the product modulo the wedge start in dimension eight.
For $S^3$ the class $\eta_3$ suspends twice to the generator
$\eta_5$ of $\pi_6S^5$. On a free summand $S^2$ the composite
$\eta_2\eta_3$ suspends twice to the generator $\eta_4\eta_5$
of $\pi_6S^4$. On a cyclic $2$-primary summand apply
\eqref{moore}. For a summand of odd order $m$, the group
$\pi_6M(\Z/m,4)$ is stable by Freudenthal and vanishes:
multiplication by $m$ is invertible on the first two positive
stable stems, both $\Z/2$ \cite[pp.~474--475]{Hatcher}.
This proves \eqref{surjpinch}.

Choose a four-cell and denote its coordinate in $D$ by
$\varepsilon:D\to\Z$. For $\beta\in\pi_4 L$ pinch a sphere out of
this cell and use the map
\[
       f_\beta:Z\longrightarrow Z\vee S^4
                         \xrightarrow{\,\id\vee(i\beta)\,}Z\vee Z
                         \xrightarrow{\rm fold}Z .
\]
The sphere maps through $L$, so $f_\beta$ induces the identity on
homology and is a homotopy equivalence. On $Q(Z)$ it acts by
\begin{equation}\label{shear}
    Q(f_\beta)v=v+\varepsilon(h_Z v)\,\Sigma^2(i\beta).
\end{equation}
To see this, project the twice suspended pinch to $\Sigma^2 Z$
and to $S^6$. The first projection induces the identity. The
second has degree $\varepsilon(h_Z v)$ on $v$, with the orientation
of the pinched sphere chosen accordingly. The relative cells
of $(\Sigma^2 Z\times S^6,\Sigma^2 Z\vee S^6)$ start in
dimension ten. Hence the two projections detect $\pi_6$ of
the wedge, and the map out of the wedge adds the two indicated
contributions.

Choose $v$ with $\varepsilon(h_Zv)=1$, possible since $h_Z$ is
onto. By \eqref{shear}, invariance and naturality of $j$,
\[
 \begin{aligned}
 j_Z\sigma\big(\Sigma^2(i\beta)\big)
  &=j_Z\sigma Q(f_\beta)v-j_Z\sigma v\\
  &=j_Z P(f_\beta)\sigma v-j_Z\sigma v=0,
 \end{aligned}
\]
since $H_2(f_\beta)=\id$. Now apply \eqref{surjpinch}.
\end{proof}

\subsection{Tensors of invariant sections}
Write
\[
 \mathcal I(A)=\{a\in A\otimes A:2a=0,\ \tau a=a\},
\]
and let $q_D:D\to\bar D$ be reduction modulo two. For
$a\in\operatorname{Aut}(A)$ write $a^{\otimes2}$ for its action
on $\mathcal I(A)$. We use $\bar\ell$ to specify exactly which
changes of basis on $\bar D$ and $A$ can occur together.

\begin{proposition}\label{tensorcriterion}
The invariant sections of $E_Z$ correspond bijectively to linear maps
$S:\bar D\to\mathcal I(A)$ satisfying
\begin{equation}\label{bigcondition}
 \begin{aligned}
           wS&=\kappa_A\bar\ell,\\
     a^{\otimes2}S&=Su\qquad\text{if }\Phi(a)\bar\ell=\bar\ell u,
 \end{aligned}
\end{equation}
where $a\in\operatorname{Aut}(A)$ and $u\in\GL(\bar D)$.
The correspondence is given by $j_Z\sigma=S q_Dh_Z$.
\end{proposition}
\begin{proof}
By Lemma~\ref{pinchkernel} an invariant section satisfies
$j_Z\sigma=\theta h_Z$ for a unique homomorphism
$\theta:D\to A\otimes A$. By \eqref{crit},
$w\theta=-\la_Z=\la_Z$. Since $\la_Z$ is killed by two,
Lemma~\ref{four} realizes the identity on $A,H_3Z$ and
$-\id$ on $D$ by a self-equivalence $f$. Thus
\[
 -\theta h_Z=\theta h_ZQ(f)=j_Z\sigma Q(f)
       =j_ZP(f)\sigma=\theta h_Z,\qquad
 (1+\tau)\theta=dw\theta=d\la_Z=0 .
\]
Since $h_Z$ is onto, $2\theta=0$. Hence $\theta$
factors uniquely as $S q_D$ with values in $\mathcal I(A)$ and
$wS=\kappa_A\bar\ell$.

Every self-equivalence induces a pair $(a,u)$ with
$\Phi(a)\bar\ell=\bar\ell u$. Conversely, for such a pair, lift
$u$ to a unimodular automorphism $\widetilde u$ of $D$ by
elementary operations. Then
\[
 \Gamma(a)\la_Z=\kappa_A\Phi(a)\bar\ell q_D
             =\kappa_A\bar\ell u q_D=\la_Z\widetilde u .
\]
Lemma~\ref{four} therefore realizes the pair with the identity on
$H_3Z$. Invariance of $\sigma$ and surjectivity of $q_Dh_Z$ now
give the second condition in \eqref{bigcondition}.

Conversely, the first equation gives $wSq_Dh_Z=-\la_Z h_Z$.
By the pullback in \eqref{crit} there is exactly one section
$\sigma$ with $j_Z\sigma=S q_Dh_Z$. If $f$ realizes $(a,u)$,
then by the second equation
\[
 j_ZP(f)\sigma=a^{\otimes2}S q_Dh_Z=S u q_Dh_Z
              =S q_Dh_ZQ(f)=j_Z\sigma Q(f).
\]
Both maps lift $Q(f)$, so $P(f)\sigma=\sigma Q(f)$.
\end{proof}

\subsection{Wedges of suspended lens spaces}
Let $L(m,1)$ denote the three-dimensional lens space, with
$m=2^r$ and $r\ge1$, and put
\[
     Z(d)=\bigvee^d\Sigma L(m,1),\qquad V_d=H_2(Z(d);\F).
\]
The summands identify $A\cong(\Z/m)^d$, $D\cong\Z^d$ and
$\Phi(A)\cong A/2A\cong V_d$. The map
$\bar\ell:\bar D\to V_d$ is an isomorphism. Indeed the inclusion
of $L(m,1)$ as the three-skeleton of $BC_m$ takes its fundamental
class to a generator of $H_3(BC_m)$, since the cellular boundary
in degree four is multiplication by $m$
\cite[Example~2.43]{Hatcher}. Thus \eqref{cyclicunit} and
\eqref{diag} give the nonzero diagonal on each summand.
Naturality with respect to the inclusions gives the assertion.

\begin{lemma}\label{realizemap}
Every linear map $g:V_d\to V_e$ is induced by a map
$f:Z(d)\to Z(e)$. For $d=e$ and $g$ invertible, $f$ may be
chosen to be a homotopy equivalence.
\end{lemma}
\begin{proof}
Lift the matrix of $g$ to an integral matrix on the fourth
homology and use its reduction modulo $m$ on the second
homology. These choices respect $\ell$ and hence
$\lambda=\kappa\ell$. Apply Lemma~\ref{four}.
If $g$ is invertible we can lift it to a unimodular matrix by
lifting elementary row operations.
\end{proof}

\begin{lemma}\label{link}
The sections of $E_{Z(d)}$ preserved by every self-map inducing
the identity on $V_d$ are in bijection with the linear sections
$F:V_d\to\TS V_d$ of $\del$. Given two such sections $F,F'$
for $Z(d),Z(e)$ and any $f:Z(d)\to Z(e)$ inducing $g$,
the corresponding sections of the suspension homomorphisms
commute with $f$ if and only if
\begin{equation}\label{tensorcondition}
                    \TS(g)F=F'g.
\end{equation}
\end{lemma}
\begin{proof}
A map to or from $Z(0)=*$ gives only the trivial compatibility
condition. We may therefore suppose $d,e>0$.
The proof of Proposition~\ref{tensorcriterion} only uses
the pinch self-equivalences and a self-equivalence acting by
$-\id$ on $D$ to obtain the factorization $j_Z\sigma=Sq_Dh_Z$
with $wS=\kappa_A\bar\ell$. All these maps induce the identity
on $V_d$. In this case
\[
 V_d\otimes_{\F}V_d\xrightarrow{\ \cong\ }(A\otimes A)[2],
 \qquad\bar x\otimes\bar y\longmapsto (m/2)(x\otimes y).
\]
The isomorphism is clear on a basis and respects transposition.
Since $\bar\ell$ is invertible, $S=\iota_A F\bar\ell$ for a
unique $F$. Now $wS=\kappa_A\del F\bar\ell=\kappa_A\bar\ell$,
so $\del F=\id$ by Lemma~\ref{algebra}. Conversely any such $F$ gives the
section $\sigma_{F\ell_Z}$ by Lemma~\ref{parameters}.

For $f:Z\to Z'$ as in the statement, put
$\sigma=\sigma_{F\ell_Z}$ and $\sigma'=\sigma_{F'\ell_{Z'}}$.
Since $P(f)\sigma$ and $\sigma'Q(f)$ both lift $Q(f)$,
\[
 \begin{aligned}
 P(f)\sigma=\sigma'Q(f)
 &\iff j_{Z'}P(f)\sigma=j_{Z'}\sigma'Q(f)\\
 &\iff \iota_{A'}\TS(g)F\ell_Zh_Z=\iota_{A'}F'g\ell_Zh_Z\\
 &\iff \TS(g)F=F'g .
 \end{aligned}
\]
Here we used \eqref{crit}, naturality and, in the last step,
surjectivity of $\ell_Zh_Z$ and injectivity of $\iota_{A'}$.

For a self-map with $g=\id$, condition \eqref{tensorcondition}
holds with $F'=F$, proving the converse in the first assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{diagrams}(a)]
Apply Lemma~\ref{link} first to the identity arrows and then to
all other arrows, which have representatives by Lemma~\ref{realizemap}.
Compatible families correspond bijectively to natural splittings
of $\del$. Now \eqref{passi} at $p=2$ dualizes to
\[
 \begin{CD}
  I(V)/I(V)^3 @>{\cong}>> \TS V\\
  @V{\pi}VV @VV{\del}V\\
  V @= V .
 \end{CD}
 \qquad t_v\bmod I(V)^3\longmapsto v\otimes v .
\]
Indeed $t_v$ and $v\otimes v$ both pair with $xy\in\Sym^2(V^*)$
to give $x(v)y(v)$. Thus compatible families correspond to
sections in Theorem~\ref{frobenius}(ii), or dually to the products
of Theorem~\ref{diagrams}. By Theorem~\ref{frobenius} they exist
precisely when $V$ is additively realizable.
\end{proof}

Once compatibility with \emph{all} maps above the identity arrows
is imposed, \eqref{tensorcondition} shows that it suffices to test
one representative of each generating arrow.

\section{Which splittings come from spaces?}\label{sec:blocks}

Put $Z=Z(d)$ and $V=V_d$. By Lemma~\ref{link} a section
preserved by every map above $\id_V$ determines a splitting
$F:V\to\TS V$. We now ask which of these sections come from
desuspensions.

\begin{proposition}\label{bool}
For a section as above the following are equivalent:
\begin{enumerate}
\item[(i)] The section is induced by a presentation
$\Sigma Y\simeq Z(d)$.
\item[(ii)] The product dual to $F$ is associative.
\item[(iii)] There is a unique unordered basis $\mathcal B$ of $V$
such that $F(v)=v\otimes v$ for all $v\in\mathcal B$.
\end{enumerate}
\end{proposition}

We use the following lemma twice: first to determine the
divisibility of cup products, then to prove associativity.
No individual form need be nonsingular.

\begin{lemma}\label{sep}
Let $E$ be a finite-dimensional vector space over $\F$ with
a family of symmetric bilinear forms $B_z$ whose diagonals
separate points: if $B_z(x,x)=0$ for all $z$, then $x=0$.
An endomorphism $L$ self-adjoint for every $B_z$ and satisfying
$B_z(Lx,x)=0$ for every $z,x$ is zero.
In particular any two endomorphisms self-adjoint for all the
forms commute.
\end{lemma}
\begin{proof}
If $L^2x=0$, then $B_z(Lx,Lx)=B_z(x,L^2x)=0$ for all $z$,
so $Lx=0$. Hence $L$ restricts to an automorphism of its image.
If $\im L\ne0$, the set $\im L\setminus\{0\}$ has odd
cardinality. Hence $L$ has an orbit of odd length $2j+1$ there. For $x$ in that orbit,
\[
 B_z(x,x)=B_z(x,L^{2j+1}x)=B_z(L^jx,L^{j+1}x)=0
\]
for every $z$, a contradiction. If $S,T$ are self-adjoint, so is
$ST+TS$, and
\[
 B_z((ST+TS)x,x)=B_z(Tx,Sx)+B_z(Sx,Tx)=0 .
\]
Thus $ST+TS=0$, that is, $ST=TS$.
\end{proof}

\subsection{The multiplication on degree-one cohomology}
Suppose $d>0$ and choose an equivalence $\Sigma Y\simeq Z$.
It gives the identifications
\[
 H_1Y\cong A\cong(\Z/m)^d,\qquad H_2Y=0,\qquad H_3Y\cong D .
\]
Put $R=\Z/m$, where $m=2^r$, and
\[
       U=H^1(Y;R)=\Hom(A,R),\qquad \bar U=U/2U=V^*.
\]
The last identification is induced by \eqref{res}, since $A$ is
free over $R$. Let $B_z$ denote the form in \eqref{pair} on
$\bar U$ for $z\in D$. By \eqref{diag}, the diagonals separate
points: $B_z(x,x)=x(\ell_Z(z))$ and $\ell_Z$ is onto.

Let $\delta:U\to H^2(Y;R)$ be the integral Bockstein $\beta_m$
followed by reduction modulo $m$. It is an isomorphism.
Indeed $H^1(Y;\Z)=0$, $H^2(Y;\Z)\cong\operatorname{Ext}^1_\Z(A,\Z)$
is killed by $m$, and $H^3(Y;\Z)$ is torsion-free since $H_2Y=0$.
Consequently both maps in
\[
 U\xrightarrow{\ \beta_m\ }H^2(Y;\Z)
    \xrightarrow{\ \bmod m\ }H^2(Y;R)
\]
are isomorphisms. Define
\begin{align*}
       \mu(x,y)&=\delta^{-1}(x\smile y),\\
       b_z(x,y)&=\langle x\smile\delta y,z\bmod m\rangle\in R
                                      \qquad(z\in D).
\end{align*}
Reduction of $b_z$ gives $B_z=B_{r,z}$ on $\bar U$. We do not
assume that $\mu$ is associative. The consequence of associativity
in cohomology that we shall use is invariance of the forms.

\begin{lemma}\label{cyclicproduct}
The forms $b_z$ are symmetric. For $x,y,t\in U$ one has
\begin{align}
 \mu(y,x)&=-\mu(x,y),& \mu(x,x)&=(m/2)x,\label{muid}\\
 b_z(\mu(x,y),t)&=b_z(x,\mu(y,t))
              =\langle x\smile y\smile t,z\bmod m\rangle .\label{balance}
\end{align}
\end{lemma}
\begin{proof}
The cochain calculation of Lemma~\ref{pairing}, reduced modulo
$m$ instead of two, proves symmetry. Graded commutativity gives the
first identity in \eqref{muid}. For the second take an
integral lift $X$ of a cocycle for $x$ and write $\delta_{\rm c}X=mD_x$,
where $\delta_{\rm c}$ denotes the cochain differential. On a
two-simplex let $a=X[01]$, $b=X[12]$ and $s=D_x[012]$, so
$X[02]=a+b-ms$. The one-cochain $L$ taking the value
$\binom{X[01]}{2}$ on an edge satisfies
\[
 (\delta_{\rm c}L)[012]=\binom b2-\binom{a+b-ms}2+\binom a2
                    \equiv -ab-(m/2)s\pmod m .
\]
Here the correction term comes from
$\binom{a+b-ms}{2}-\binom{a+b}{2}=-ms(a+b)+ms(ms+1)/2$.
Thus $x\smile x=(m/2)\delta x$ in $H^2(Y;R)$, since $m/2$ is
its own negative in $R$. Finally, by symmetry and graded commutativity,
\[
 \begin{aligned}
 b_z(\mu(x,y),t)&=b_z(t,\mu(x,y))
       =\langle t\smile x\smile y,z\bmod m\rangle\\
       &=\langle x\smile y\smile t,z\bmod m\rangle
       =b_z(x,\mu(y,t)).
 \end{aligned}
\]
\end{proof}

\begin{lemma}\label{division}
The image of $\mu$ lies in $(m/2)U$.
\end{lemma}
\begin{proof}
For $r=1$ there is nothing to prove. Assume the assertion fails
and choose the largest $a$ with $\mu(U,U)\subseteq 2^aU$.
Thus $a<r-1$. The first nonzero reduction of $\mu$ is
\[
 \bar U\times\bar U\longrightarrow 2^aU/2^{a+1}U\cong\bar U,
 \qquad (\bar x,\bar y)\longmapsto \mu(x,y)\bmod 2^{a+1}U .
\]
Changing either lift adds an element of $2^{a+1}U$. Denote
this product by $p$ and omit the bars. By \eqref{muid} it is
alternating, hence symmetric. For $L_xy=p(x,y)$, reduction of
\eqref{balance} in $2^aR/2^{a+1}R$ gives
\[
 \begin{aligned}
 B_z(L_xy,t)&=B_z(p(y,x),t)=B_z(y,p(x,t))=B_z(y,L_xt),\\
 B_z(L_xy,y)&=B_z(x,p(y,y))=0 .
 \end{aligned}
\]
Lemma~\ref{sep} gives $L_x=0$ for every $x$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bool}]
The case $d=0$ is immediate. Suppose (i) holds. As $U$ is
free over $R$, the map $(m/2)x\mapsto\bar x$ identifies
$(m/2)U$ with $\bar U$. Let $\bar x*\bar y$ be the image of
$\mu(x,y)$ under this isomorphism. By Lemma~\ref{division},
\[
    \mu(2U,U)=\mu(U,2U)=2\mu(U,U)\subseteq 2(m/2)U=0.
\]
Thus the product is independent of the lifts.
Writing $\mu(x,y)=(m/2)u$ and $\mu(y,t)=(m/2)v$, we obtain
from \eqref{balance}
\[
  (m/2)\big(b_z(u,t)-b_z(x,v)\big)=0
    \quad\Longleftrightarrow\quad b_z(u,t)\equiv b_z(x,v)\pmod 2 .
\]
Together with \eqref{muid} this gives, on omitting bars,
\begin{equation}\label{idempotent}
        x*y=y*x,\qquad x*x=x,\qquad
        B_z(x*y,t)=B_z(x,y*t).
\end{equation}
The last identity and commutativity make every $L_x:y\mapsto x*y$
self-adjoint. Thus Lemma~\ref{sep} gives $L_tL_x=L_xL_t$, whence
\[
       (x*y)*t=L_tL_xy=L_xL_ty=x*(y*t).
\]

It remains to identify this product with the one dual to $F$.
By \eqref{diag}, \eqref{idempotent} and associativity,
\[
 \begin{aligned}
 (x*y)(\ell_Z(z))
    &=B_z(x*y,x*y)=B_z(x,y*(x*y))\\
    &=B_z(x,x*(y*y))=B_z(x*x,y)\\
    &=B_z(x,y)=F(\ell_Z(z))(x,y).
 \end{aligned}
\]
For the last equality, Lemmas~\ref{parameters} and~\ref{link}
identify the tensor of the presentation with $F\ell_Z$. Since
$\ell_Z$ is onto, $*$ is the product dual to $F$. This proves (ii).

To deduce (iii) from (ii), note that the left multiplications
are commuting idempotents. Splitting successively into images and kernels
gives a simultaneous eigenbasis of $V^*$. The product of two
different basis vectors lies on both lines and hence is zero.
Each basis vector squares to itself. Thus multiplication is
coordinatewise, and the dual basis satisfies (iii). In fact
\[
    \mathcal B=\{v\in V\setminus\{0\}:F(v)=v\otimes v\},
\]
since the tensor square of a sum of two or more distinct basis
vectors has nonzero mixed entries. This proves uniqueness.

Finally, for $Y=\bigvee^d L(m,1)$, the pairings on the fundamental
classes of the summands give the diagonal tensors of the summand
basis by \eqref{cyclicunit} and naturality for the inclusions.
Postcomposing the standard presentation by a self-equivalence
realizing any given change of basis (Lemma~\ref{realizemap})
produces the section specified by that basis, by \eqref{action}.
This proves (i).
\end{proof}

\subsection{Maps between the wedges}
\begin{proof}[Proof of Theorem~\ref{diagrams}(b)]
Write $F_i$ for the splitting associated to a basis $\mathcal B_i$
by Proposition~\ref{bool}. For $g=V(a)$, the identity
$\TS(g)F_i=F_jg$ holds precisely when it holds on the vectors
$v\in\mathcal B_i$. For such a vector it reads
\[
                    g(v)\otimes g(v)=F_j(g(v)).
\]
By the uniqueness assertion just proved, this holds if and only
if $g(v)$ is zero or belongs to $\mathcal B_j$. Lemma~\ref{link}
now gives the required bijection.

Given a coherent family of bases, take the wedge of one copy
of $L(m,1)$ for each basis vector. On each summand an arrow
is either the identity onto the indicated summand or the constant
map. These maps compose strictly. As in the last paragraph of
the preceding proof we can identify their suspensions with the
$Z_i$ using the prescribed bases. The resulting maps of
suspensions induce the specified maps on mod-two homology.
\end{proof}

On the dual side these arrows preserve multiplication, but they
need not preserve units: an arrow on $V$ may kill a basis vector.

\section{Symmetries of a suspension}\label{sec:groups}

For a group regarded as a one-object category, a coherent basis
is a permutation basis. We recall the standard criterion for
summands of permutation modules.

\begin{lemma}\label{sylow}
Let $H$ be a finite group, $S$ a Sylow $p$-subgroup, and $V$
a finite-dimensional $kH$-module over a field of characteristic
$p$. Then $V$ is a summand of a permutation module if and only
if its restriction to $S$ is a permutation module.
\end{lemma}
\begin{proof}
Only finitely many $H$-orbits occur in the image of a basis of
$V$, so we may take the permutation module finite dimensional.
Each transitive permutation module for $S$ is indecomposable:
its fixed space has dimension one, whereas every nonzero
$S$-module has a nonzero fixed vector. To see the latter, for
$S\ne1$ take a central element $c$ of order $p$ and apply
induction to the action of $S/\langle c\rangle$ on $\ker(c-1)$,
which is nonzero since $(c-1)^p=0$. Necessity follows by
Krull--Schmidt applied to the orbit decomposition.

Conversely, $kH\otimes_{kS} V$ is a permutation module when $S$
permutes a basis of $V$. The map $h\otimes v\mapsto hv$ has the
$H$-linear section
\[
      v\longmapsto [H:S]^{-1}\sum_{hS\in H/S} h\otimes h^{-1}v .
\]
Each term is independent of the representative of $hS$, and
$[H:S]$ is a unit in $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{group}]
Take $V=H_2(Z;\F)$ with its $H$-action. Why does it suffice
to test homotopy equivalences in Theorem~\ref{diagrams}?
The pinch maps and the map acting by $-\id$ on $D$ in the proof
of Lemma~\ref{link} are equivalences over $\id_V$. Thus an
$\mathcal E_H$-fixed section already has the form $\sigma_{F\ell_Z}$.
Every $g\in H$ lifts to an equivalence by Lemma~\ref{realizemap},
and \eqref{tensorcondition} depends only on $g$. Hence the
section is compatible with all maps above $H$.
Now apply Theorem~\ref{diagrams} and Lemma~\ref{sylow}, noting
that invertible arrows must permute a coherent basis.
\end{proof}

For a cyclic $2$-group, a module over $\F$ is a permutation module
if and only if every Jordan block of a generator has $2$-power
size: a $2^a$-cycle gives the block $\F[t]/((t-1)^{2^a})$. For related
decompositions of symmetric and exterior powers see
Himstedt and Symonds \cite{HS} and Korhonen \cite{Kor}.

\begin{corollary}\label{fieldaction}
In Theorem~\ref{group}, let $n\ge2$ and identify $V$ with the
additive group of $K=\mathbb F_{2^n}$. For $H=K^\times$ acting
by multiplication, exactly one section is fixed by $\mathcal E_H$
and it is not induced by a desuspension.
\end{corollary}
\begin{proof}
Theorem~\ref{group} gives existence but excludes desuspensions:
$H$ has odd order and acts transitively on $2^n-1>n$ nonzero
vectors. By \eqref{forms} and Lemma~\ref{link}, uniqueness follows
if $\Hom_H(V,\bigwedge^2_{\F}V)=0$. A generator $a$ of $K^\times$
generates $K$ over $\F$, so its eigenvalues on $V$ are its
Galois conjugates. Over $K$ we obtain
\[
  \begin{array}{c|c}
     V & a^{2^i}\quad(0\le i<n)\\
     \bigwedge^2 V & a^{2^i+2^j}\quad(0\le i<j<n).
  \end{array}
\]
For $n\ge3$ the sums are less than $2^n-1$ and have two nonzero
binary digits. For $n=2$ the only sum gives eigenvalue one.
The lists are disjoint, so the Hom group is zero.
\end{proof}

\begin{example}\label{three}
Take $Z=\Sigma(\mathbb{RP}^3\vee\mathbb{RP}^3)$.
On each summand $\ell$ is reduction modulo two. Hence the top
cell attaches by $2i_*\eta_2\in\pi_3M(\Z/2,2)$, where $i$ is
the bottom inclusion (Lemma~\ref{whitehead} and \eqref{ell}).
Since $2\eta_3=0$, we have
\[
  \Sigma^2 Z\simeq \bigvee_{j=1}^2\big(M(\Z/2,4)\vee S^6\big),
  \qquad Q(Z)\cong(\Z/4)^2\oplus\Z^2
\]
by \eqref{moore} and the dimension argument of Lemma~\ref{pinchkernel}.
By Theorem~\ref{A}, $\ker E_Z\cong\Z/2$. The sections form a torsor
for $\Hom(Q(Z),\Z/2)\cong(\Z/2)^4$, so there are sixteen.

Exactly four sections are fixed by all self-maps above the identity
of $V=H_2(Z;\F)$: each basis vector has two lifts through $\del$
(Lemma~\ref{link}). Three come from the three unordered bases
(Proposition~\ref{bool}). In any basis $e_1,e_2$ the fourth is
given by
\[
 F(e_1)=\begin{pmatrix}1&1\\1&0\end{pmatrix},
 \quad F(e_2)=\begin{pmatrix}0&1\\1&1\end{pmatrix},
 \quad F(e_1+e_2)=\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
For $v\ne0$ this says $F(v)=v\otimes v+\alpha(e_1\wedge e_2)$.
Since $e_1\wedge e_2$ is the unique nonzero element of
$\bigwedge^2 V$, the splitting is $\GL_2(\F)$-equivariant.
It is the only one by Corollary~\ref{fieldaction}. In the dual
basis $x,y$ we have $x*y=x+y$, so
\[
              (x*x)*y=x+y\ne y=x*(x+y)=x*(x*y).
\]
Thus Proposition~\ref{bool} excludes a desuspension.
\end{example}

\section{Cyclic summands of different orders}\label{sec:mixed}

Let $Z$ satisfy the hypotheses of Proposition~\ref{tensorcriterion}:
it is a simply connected finite four-complex homotopy equivalent
to a suspension, with $H_3Z$ free and $D=H_4Z\ne0$.
Cyclic summands of different orders in $A=H_2Z$ can restrict
the action on $\bar D$. They can also give rise to invariant
tensors outside $\iota_A\inv(A)$.

\subsection{The common action on the top classes}

For each nonzero $V_r=\Phi_r(A)$ let
$\ell_r:\bar D\to V_r$ be the corresponding component of
$\bar\ell$. Put
\begin{equation}\label{jointgroup}
 G=\left\{(u,(g_r)_r)\in\GL(\bar D)\times\prod_r\GL(V_r):
                  g_r\ell_r=\ell_r u\text{ for every }r\right\}.
\end{equation}
The image of $G$ on $\bar D$ is the common stabilizer of the
subspaces $\ker\ell_r$. Indeed, an automorphism preserving these
subspaces induces an automorphism of each $\im\ell_r$, which
extends to $V_r$ by choosing a complement. Also, every tuple
$(g_r)_r$ lifts to an automorphism of $A$ by lifting on the
summands of each order separately. Thus all pairs in
\eqref{jointgroup} are realized by self-equivalences of $Z$.

Write $\mathcal L_Z$ for the set of linear maps
$T:\bar D\to\inv(A)$ satisfying
\[
             \del T=\bar\ell,\qquad
             T_r u=\TS(g_r)T_r\quad ((u,(g_r)_r)\in G).
\]
Here $T_r$ is the component with values in $\TS V_r$. These
conditions give a finite system of linear equations over $\F$.
Thus the existence and count below involve only the groups
$H_2Z$, $H_4Z$ and the map $\ell_Z$.

To state the count, list in increasing order the exponents $r$
for which $V_r\ne0$, adjoining $\infty$ at the end if $A$ has
a free summand. Give each finite entry multiplicity $\dim V_r$
and give $\infty$ multiplicity $\rk A$. Let $e(A)$ be the number
of consecutive pairs in this list for which both multiplicities
are one. For example, for $A=\Z/2\oplus\Z/8$ the list is $1,3$,
so $e(A)=1$ even though the two exponents differ by two.

\begin{criterion}\label{mixedcount}
Let $Z$ be as above and put $d=\dim_{\F}\Hom_G(\bar D,\F)$,
where $G$ acts trivially on $\F$. Then
\[
  \#\{\text{invariant sections of }E_Z\}
                 =|\mathcal L_Z|\,2^{e(A)d}.
\]
In particular, an invariant section exists if and only if
$\mathcal L_Z\ne\varnothing$. Exactly $|\mathcal L_Z|$ invariant
sections are of the form $\sigma_T$ in \eqref{twoinclusions}.
Hence at most $|\mathcal L_Z|$ invariant sections come from
desuspensions.
\end{criterion}

\begin{proof}
Choose a primary decomposition of $A$ and write $A_r$ for the
sum of the cyclic summands of order $2^r$ and $A_\infty$ for
the free summand. Denote the chosen generators by $a_i$, and
their exponents by $r_i$, using $\infty$ for infinite order.
Odd primary summands make no contribution to $(A\otimes A)[2]$.
By the tensor calculation in the proof of Lemma~\ref{link}
on each finite $A_r$, the part of $\mathcal I(A)$ supported on the squares
$A_r\otimes A_r$ is $\iota_A\inv(A)$. A basis for the remaining
part consists of the mixed tensors
\begin{equation}\label{crossorder}
   c_{ij}=2^{r_i-1}(a_i\otimes a_j+a_j\otimes a_i),
                                  \qquad r_i<r_j .
\end{equation}
Each is killed by $w$, since the cross-effect of $\gamma$ is
symmetric and is killed by $2^{r_i}$ on this pair.

Put $N=\ker(\operatorname{Aut}(A)\to\prod_r\GL(V_r))$.
By naturality $N$ fixes $\iota_A\inv(A)$ pointwise. Suppose
an $N$-fixed tensor has a nonzero coefficient at $c_{ij}$.
If a third generator $a_l$ satisfies $r_i\le r_l\le r_j$,
the following shears belong to $N$. The last column gives one
coordinate of the change in $c_{ij}$:
\[
 \begin{array}{c|c|c}
 \text{condition}&\text{shear}&\text{change}\\ \hline
 r_l<r_j\ \text{or}\ r_l=r_j=\infty
     & a_j\mapsto a_j+a_l &(i,l):\ 2^{r_i-1}\\
 r_i<r_l=r_j<\infty
     & a_i\mapsto a_i+2^{r_j-r_i}a_l &(l,j):\ 2^{r_j-1}
 \end{array}
\]
Indeed the added maps respect orders and induce zero on each
$V_r$. In each row the indicated change is nonzero and no other
mixed tensor contributes to that coordinate of the change.
Thus only the pairs counted by $e(A)$ can occur.

Conversely let $r=r_i<s=r_j$ be such a pair and let
$f\in\operatorname{Aut}(A)$. In $2^{r-1}f(a_i)\otimes f(a_j)$
the component of exponent $t$ in the first factor contributes
nothing for $t<r$, and $t=\infty$ is impossible since $a_i$ is
torsion. For finite $s$ the second exponent $u$ is also finite.
For $t\ge r$ the coefficient in the $(t,u)$ block is divisible by
\[
       2^{r-1}2^{t-r}2^{\max(0,u-s)}
                    =2^{t-1+\max(0,u-s)} .
\]
The block has exponent $2^{\min(t,u)}$, so a nonzero term
requires $r\le t\le u\le s$. For $s=\infty$ the same inequalities
follow from the factor $2^{t-1}$ alone. There is no intermediate
exponent. Equal exponents give a repeated generator by multiplicity
one and disappear on symmetrizing, since the term is killed by
two. Only $(r,s)$ remains. Both diagonal coefficients of $f$
are odd by invertibility on the corresponding $V_r,V_s$ or
the free quotient. Hence $f^{\otimes2}c_{ij}=c_{ij}$.

We have thus obtained a direct sum of $\operatorname{Aut}(A)$-modules
\[
             \mathcal I(A)^N
              =\iota_A\inv(A)\oplus
                  \bigoplus_{\text{pairs counted by }e(A)}\F c_{ij},
\]
with trivial action on the second summand.
Each element of $N$ is compatible with $u=\id$ on $\bar D$, so
the map $S$ of Proposition~\ref{tensorcriterion} takes values
in this fixed subspace. By Lemma~\ref{algebra} its first component
is $\iota_A T$ for $T\in\mathcal L_Z$. Each remaining component
is an arbitrary $G$-invariant functional on $\bar D$, independently
of the others. Conversely these choices satisfy both equations
in \eqref{bigcondition}. Lemma~\ref{parameters} identifies the
sections with all mixed coordinates zero as precisely those of
the form $\sigma_{Tq_D}$. This proves both counts.
\end{proof}

For instance, take $A=\Z/2\oplus\Z/8$ with generators $a_1,a_2$
and let $Z=M(A,2)\vee S^4$.
Here $\bar\ell=0$ and each $V_r$ has dimension at most one.
The only lift in $\mathcal L_Z$ is zero, while $e(A)=d=1$.
There are two invariant sections. The section from the evident
wedge presentation is the only one induced by a desuspension.
On a lift of the top generator the two sections differ by
$[a_1,a_2]$, by \eqref{crit} and \eqref{crossorder}.

\subsection{A rank criterion}
We now use the common action in \eqref{jointgroup}. Suppose that
\[
 A=(\Z/2)^n\oplus\bigoplus_{j=1}^q\Z/2^{s_j},\qquad
 n\ge3,\quad q\ge1,\quad 1<s_1<\cdots<s_q,
\]
and $\ell_1:\bar D\to V_1$ is an isomorphism. Use $\ell_1$
to identify $\bar D$ with $V=V_1$. Each $V_{s_j}$ is a line,
so its component gives a linear functional $p_j$ on $V$. Put
\[
             P:V\longrightarrow\F^q,\qquad
             P(x)=(p_1(x),\ldots,p_q(x)).
\]

\begin{proposition}\label{ranktest}
Under these hypotheses $E_Z$ admits an invariant section if and only if $P$
has rank $n$. If it does, every section induced by a desuspension
is invariant and the total number of invariant sections is
\[
                         2^{n(\binom n2+q-1)} .
\]
\end{proposition}
\begin{proof}
In \eqref{jointgroup}, the map on $\bar D$ must agree with
the map on $V$, and the action on each $V_{s_j}$ is trivial.
Thus $G$ acts on $V$ as $H=\{g\in\GL(V):Pg=P\}$.
The lifts of the $p_j$ through the diagonal are unique. Thus we
need only decide whether $\del:\TS V\to V$ has an
$H$-equivariant linear section. By Theorem~\ref{frobenius} and
Lemma~\ref{sylow}, this is equivalent to the existence of a
basis of $V$ permuted by a Sylow $2$-subgroup of $H$.

If $P$ is injective, $H$ is trivial, so every lift is equivariant.
There are $2^{n\binom n2}$ lifts, since
$\ker\del\cong\bigwedge^2_{\F} V$. In particular every induced
section is invariant by \eqref{action}. Here $d=n$ and $e(A)=q-1$,
which gives the count by Theorem~\ref{mixedcount}.

Conversely let $0\ne v\in\ker P$. The group $H$ contains the
elementary abelian group of shears
\[
       g_\lambda(x)=x+\lambda(x)v,\qquad
       \lambda\in V^*,\quad \lambda(v)=0.
\]
It has order $2^{n-1}\ge4$, and every nonidentity element
satisfies $\rk(g_\lambda-\id)=1$. If a Sylow $2$-subgroup
permuted a basis, so would this subgroup, by conjugacy.
In a permutation basis an involution of this rank is a single
transposition. Two distinct commuting transpositions are disjoint,
so their product has rank two after subtracting the identity.
This contradicts the rank-one property.
\end{proof}

Put $L_j=L(2^j,1)$, so $L_1=\mathbb{RP}^3$.
\begin{criterion}\label{distributiontheorem}
Let $n\ge3$, $q\ge1$ and $1<s_1<\cdots<s_q$. Start with $n$
copies of $L_1$ and take the connected sum of $L_{s_j}$ with the
$\rho(j)$th copy, where
$\rho:\{1,\ldots,q\}\to\{1,\ldots,n\}$. Let $Z$ be the suspension
of the wedge of the $n$ resulting three-manifolds. The homotopy
type of $\Sigma Z$ is independent of $\rho$. The homomorphism
$E_Z$ has an invariant section if and only if $\rho$ is onto.
In that case every section induced by a desuspension is invariant.
\end{criterion}

\begin{proof}
Let $N_i$ denote the connected sum containing the $i$th copy of
$L_1$, taking $N_i=L_1$ if $\rho^{-1}(i)$ is empty.
Pinching the separating spheres gives a map from $N_i$ to the
wedge of its summands. This map identifies first homology with
the direct sum and sends $[N_i]$ to the sum of the fundamental
classes. By the lens space calculation in Section~\ref{sec:symmetries}
and naturality of \eqref{diag}, in the resulting bases we have
\begin{equation}\label{coordmatrix}
        \ell_1=I_n,\qquad P_{ji}=
           \begin{cases}1&\rho(j)=i,\\0&\rho(j)\ne i.\end{cases}
\end{equation}
The columns of $P$ have disjoint supports. They are independent
if and only if none is zero, which says exactly that $\rho$ is
onto. Proposition~\ref{ranktest} gives the assertion about sections.

To see why $\Sigma Z$ is independent of $\rho$, use the model
of Lemma~\ref{four}. Its three-skeleton is $M(A,2)$, since each
$N_i$ is a rational homology sphere. Each attaching map is in
the image of $\kappa_A$ since $Z$ is a suspension. For a generator
$a$ of order $2^r$ the corresponding element
$\kappa_r(\bar a)=2^r\gamma(a)$ is represented by $2^r a\eta_2$
in $\pi_3M(A,2)$, where $a$ also denotes a representing sphere.
Its suspension vanishes since $2\eta_3=0$. Thus
\[
             \Sigma Z\simeq M(A,3)\vee\bigvee^n S^5 .
\]
In particular the suspension homomorphisms for different choices
of $\rho$ are isomorphic by naturality.
\end{proof}

For instance, take $n=q=3$, use the exponents $2,3,4$,
and compare
\begin{equation}\label{distribution}
\begin{aligned}
 X&=\Sigma\big((L_1\mathbin{\#}L_2\mathbin{\#}L_3\mathbin{\#}L_4)
                         \vee L_1\vee L_1\big),\\
 X'&=\Sigma\big((L_1\mathbin{\#}L_2)\vee
                     (L_1\mathbin{\#}L_3)\vee(L_1\mathbin{\#}L_4)\big).
\end{aligned}
\end{equation}
In either case $H_2\cong(\Z/2)^3\oplus\Z/4\oplus\Z/8\oplus\Z/16$,
$H_3=0$ and $H_4\cong\Z^3$. An equivalence $f:\Sigma X\to\Sigma X'$
gives
\[
\begin{CD}
 \pi_5(\Sigma X) @>{E_X}>> \pi_6(\Sigma^2 X)\\
 @V{f_*}V{\cong}V @VV{(\Sigma f)_*}V\\
 \pi_5(\Sigma X') @>{E_{X'}}>> \pi_6(\Sigma^2 X').
\end{CD}
\]

Both rows split. For the two spaces in \eqref{distribution} we have
\[
   P_X=\begin{pmatrix}1&0&0\\1&0&0\\1&0&0\end{pmatrix},
   \qquad
   P_{X'}=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\end{pmatrix}.
\]

For both spaces the components of $\bar\ell$ have ranks $3,1,1,1$
and the spherical subgroup is $2D$ by \eqref{spherical}, since
$\ell_1$ is injective.
The intersection of the kernels of the three higher components
is a plane for $X$ and is zero for $X'$. Thus $E_X$ has no
invariant section, whereas $E_{X'}$ has $2^{15}$. Of the latter
only $2^9$ are represented by forms in \eqref{twoinclusions}:
the two mixed tensors between successive higher orders each
supply three more binary parameters. In particular, while every
induced section for $X'$ is invariant, most invariant sections
cannot be induced.

\subsection{The homotopy types for a prescribed matrix}
What happens if we allow arbitrary rows in \eqref{coordmatrix}?

\begin{corollary}\label{images}
Fix $n,q,s_1,\ldots,s_q$ and $A$ as in Proposition~\ref{ranktest}.
Consider simply connected finite four-complexes $Z$ homotopy
equivalent to suspensions with $H_2Z\cong A$, $H_3Z=0$,
$H_4Z\cong\Z^n$ and $\ell_1$ an isomorphism. Then
\[
              Z\longmapsto\im P\subseteq\F^q
\]
induces a bijection between their homotopy types and the
subspaces of $\F^q$ of dimension at most $n$. All these spaces
become homotopy equivalent after one suspension. The homomorphism
$E_Z$ admits an invariant section exactly when $\dim\im P=n$.
\end{corollary}
\begin{proof}
Each one-dimensional $V_{s_j}$ is canonically identified with
$\F$. Thus $\im P$ is independent of the identifications used
to define $P$, and is preserved by homotopy equivalences.
Conversely, let $P,P'$ have the same image. Choose compatible
bases of their kernels and lift a common basis of their image.
This gives $g\in\GL(V)$ with $P'g=P$. Using $\ell_1$ and
$\ell'_1$ to identify the two source spaces with $V$, the pair
of maps $g$ on the sources and $g\oplus\id$ on the targets
intertwines the maps $\bar\ell$ and $\bar\ell'$:
\[
        \begin{pmatrix} I_n\\ P'\end{pmatrix}g
         =\begin{pmatrix}g&0\\0&I_q\end{pmatrix}
                   \begin{pmatrix}I_n\\P\end{pmatrix}.
\]
Lift the map on the sources to a unimodular integral matrix
and the map on the targets to an automorphism of $A$. These
lifts intertwine the Whitehead homomorphisms, so
Lemma~\ref{four} gives the required homotopy equivalence.

To realize every $P$ using the same two-skeleton, put
\[
       L=\bigvee_{i=1}^n L_1\vee\bigvee_{j=1}^q L_{s_j}
\]
with the standard CW structures, and denote the corresponding
fundamental classes by $a_i$ and $b_j$. For $1\le i\le n$
choose the class
\[
                    a_i+\sum_j \epsilon_{ji}b_j,\qquad
                \epsilon_{ji}\in\{0,1\},\quad
                    \epsilon_{ji}\bmod 2=P_{ji}.
\]
Put $K=L^{(2)}$. The relative Hurewicz map $\pi_3(L,K)\to H_3(L,K)$
is onto: the characteristic disks, based by paths in $K$,
map to the cellular generators. Lift the images of the displayed classes
in $H_3(L,K)$ to relative disks. Attach $n$ three-cells to $K$
by their boundaries, obtaining $g:Y_P\to L$ equal to the
inclusion on $K$. Since $H_3K=H_2K=0$, the diagram
\[
 \begin{CD}
 H_3Y_P @>{\cong}>> H_3(Y_P,K) @>{\cong}>> \Z^n\\
 @V{g_*}VV @VV{g_*}V @.\\
 H_3L @>{\cong}>> H_3(L,K)
 \end{CD}
\]
shows that $g_*$ takes a basis to the prescribed classes.
Also $H_2Y_P=0$ and $g_*$ is an isomorphism on $H_1$.
Thus $\Sigma Y_P$ has $\ell_1=I_n$ and matrix $P$ by \eqref{diag}.

The splitting
$\Sigma Z\simeq M(A,3)\vee\bigvee^n S^5$ follows exactly as in
the proof of Theorem~\ref{distributiontheorem}. The last assertion
is Proposition~\ref{ranktest}.
\end{proof}

In particular if $q=n$ there is exactly one homotopy type in
this family for which an invariant section exists, namely that of
$\bigvee_{i=1}^n\Sigma(L_1\mathbin{\#}L_{s_i})$.

\section{Further questions}\label{sec:future}

\subsection{How many quotients are needed?}
Bauer et al.\ \cite[Section~11]{BBOS} ask whether every
representation of the outward five-star is additively
realizable. Over $\F$, Theorem~\ref{star} shows that any
counterexample has an arrow of rank at least two with kernel of
dimension at least two. Thus the centre has dimension at least four.
The remaining problem can be phrased entirely in terms of subspaces.

Let $f_i:V\to V_i$ be the arrows and put $W_i=\im f_i^*\subseteq V^*$.
By Theorem~\ref{frobenius}, additive realizability over $\F$ is
equivalent to the existence of a commutative bilinear product on
$V^*$ with $x*x=x$ for which each $W_i$ is a subalgebra. Necessity
follows from naturality. Conversely, choose a splitting
$V_i^*\cong W_i\oplus\ker f_i^*$ so that $f_i^*$ is projection
followed by inclusion. Give $W_i$ the inherited product and
$\ker f_i^*$ a coordinatewise product in any basis. With mixed
products zero, each $f_i^*$ preserves multiplication.

\emph{Question.} Can any five subspaces of a finite-dimensional
$\F$-space be made subalgebras of a single commutative bilinear
product satisfying $x*x=x$?

\subsection{When the diagonals do not separate points}
The proof of Proposition~\ref{bool} uses the fact that the
diagonals of the cup product pairings separate points. This
condition enters twice: in dividing the multiplication over
$\Z/2^r$ and in proving associativity over $\F$. If $H_1Y$
is a sum of cyclic groups of order $2^r$ and $H_2Y=0$,
one may instead ask when the common radical of the forms
can be discarded.

\emph{Question.} Suppose $r>1$ and $Z$ is the wedge of two
copies of $\Sigma L(2^r,1)$ and one or more copies of
$M(\Z/2^r,2)$. Does the section given by extending the tensor of
Example~\ref{three} by zero on the extra coordinates, using the
same two matrices at order $2^r$, come from a desuspension?

The extra coordinates lie in the common radical modulo two.
Products involving them may nevertheless be nonzero over
$\Z/2^r$, so the argument of Lemma~\ref{division} does not
apply directly.

\end{document}